\documentclass{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{tikz,graphicx}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Integrality of ribbon graphs and Frobenius divisibility in spherical fusion categories},
 pdfauthor={Wentao Zhao},
 pdfsubject={Ribbon graph integrality, non-Archimedean valuations and spherical fusion categories},
 pdfkeywords={Ribbon graphs, symmetric Frobenius algebras, fusion categories, non-Archimedean valuations, Kaplansky sixth conjecture}}
\definecolor{ink}{gray}{0}
\definecolor{accent}{gray}{0.23}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}
\numberwithin{equation}{section}

\newcommand{\B}{\mathcal B}
\newcommand{\T}{\mathcal T}
\newcommand{\OO}{\mathcal O}
\newcommand{\id}{\mathrm{id}}
\newcommand{\one}{\mathbf 1}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\coev}{\operatorname{coev}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\vmin}{v_{\min}}
\newcommand{\fp}{\mathfrak u}
\newcommand{\NN}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\RR}{\mathbb R}

\newcommand{\C}{\mathcal C}
\newcommand{\Dim}{\operatorname{Dim}}
\newcommand{\Zbar}{\overline{\mathbb Z}}
\newcommand{\rev}{\widetilde{\operatorname{ev}}}
\newcommand{\rcoev}{\widetilde{\operatorname{coev}}}
\newcommand{\FP}{\operatorname{FPdim}}
\newcommand{\liftpicture}{%
\begin{tikzpicture}[x=.90cm,y=.86cm,baseline=(current bounding box.center),every node/.style={font=\small},
 a/.style={draw=accent,line width=1.13pt},w/.style={draw=ink,line width=1pt},over/.style={preaction={draw=white,line width=4.3pt}}]
 \draw[a] (0,2.8) -- (0,.70) .. controls (0,-.04) and (1.04,-.04) .. (1.04,.7);
 \draw[w] (2.14,0)--(2.14,.7) .. controls (2.14,1.07) and (1.04,1.28) .. (1.04,1.65);
 \draw[a,over] (1.04,.7) .. controls (1.04,1.07) and (2.14,1.28) .. (2.14,1.65);
 \draw[a] (2.14,1.65) .. controls (2.14,2.02) and (1.04,2.23) .. (1.04,2.6) .. controls (1.04,2.84) and (.72,3.05) .. (.52,3.17);
 \draw[w,over] (1.04,1.65) .. controls (1.04,2.02) and (2.14,2.23) .. (2.14,2.6) -- (2.14,3.70);
 \draw[a] (0,2.8) .. controls (0,2.95) and (.35,3.08) .. (.52,3.17) -- (.52,3.70);
 \fill[accent] (.52,3.17) circle (2.4pt);
 \node[above,text=accent] at (.52,3.70) {$A$};
\node[above,text=ink] at (2.14,3.70) {$V$};
\node[below,text=ink] at (2.14,0) {$V$};
 \node[below,text=accent] at (.52,.11) {$C$};
 \node[left,text=accent] at (.42,3.28) {$m$};
\node[right,text=ink] at (2.19,2.15) {$c_{V,A}$};
\node[right,text=ink] at (2.19,1.13) {$c_{A,V}$};
\end{tikzpicture}}
\newcommand{\cutpicture}{%
\begin{tikzpicture}[x=.87cm,y=.87cm,every node/.style={font=\small},
 a/.style={draw=accent,line width=1.13pt},wire/.style={draw=ink,line width=1.09pt},
 cut/.style={draw=ink!60,densely dashed,line width=.85pt}]
 \foreach \x in {0,3.8,7.1,8.9,10.7}{
  \draw[a] (\x-.64,0) .. controls (\x-.4,.66) and (\x+.4,.66) .. (\x+.64,0)
  .. controls (\x+.4,-.66) and (\x-.4,-.66) .. (\x-.64,0);
  \fill[accent] (\x-.64,0) circle (2.3pt);
  \fill[accent] (\x+.64,0) circle (2.3pt);
 }
 \draw[wire,rounded corners=6pt] (-.64,0)--(-.91,0)--(-.91,.92)--(-.27,.92);
 \draw[wire,rounded corners=6pt] (.64,0)--(.91,0)--(.91,.92)--(.27,.92);
 \draw[cut] (-.27,.92)--(.27,.92);
 \draw[wire] (3.8-1.12,0)--(3.8-.64,0) (3.8+.64,0)--(3.8+1.12,0);
 \draw[wire] (7.1+.64,0)--(8.9-.64,0) (8.9+.64,0)--(10.7-.64,0);
 \draw[wire,rounded corners=6pt] (7.1-.64,0)--(7.1-.91,0)--(7.1-.91,.92)--(10.7+.91,.92)--(10.7+.91,0)--(10.7+.64,0);
 \draw[->,ink!80] (1.36,.09)--(2.24,.09);
 \draw[->,ink!80] (5.15,.09)--(5.96,.09);
 \node at (0,-.95) {$\Tr(T)$};
 \node at (3.8,-.95) {$T$};
 \node at (8.9,-.95) {$\Tr(T^3)$};
\end{tikzpicture}}

\newcommand{\insdiagram}{%
\begin{tikzpicture}[x=.86cm,y=.80cm,every node/.style={font=\small},
 insa/.style={draw=accent,line width=1.08pt},
 insx/.style={draw=ink,line width=.93pt},
 insov/.style={preaction={draw=white,line width=4pt}}]
\def\iiwire##1##2##3{\draw[##3] (##1,##2)--++(0,.54);}
\def\iicross##1##2##3##4{%
 \draw[##4] (##1+1,##2) .. controls ++(0,.22) and ++(0,-.22) .. (##1,##2+.54);
 \draw[##3,insov] (##1,##2) .. controls ++(0,.22) and ++(0,-.22) .. (##1+1,##2+.54);}
\def\iiframe{%
 \foreach \n/\z/\st in {0/X/insx,1/A_1/insa,2/Y/insx,3/A_2/insa}{
  \node[below] at (\n,-.13) {$\z$};
  \draw[\st] (\n,-.13)--(\n,0);
 }
 \draw[insa] (0,2.16)--(0,2.33) (1,2.16)--(1,2.33);
 \node[text=ink,inner sep=2.6pt,anchor=south] at (.5,2.32) {$q\star q$};
 \draw[insx] (2,2.16)--(2,2.33) (3,2.16)--(3,2.33);
 \node[above] at (2,2.34) {$X$};\node[above] at (3,2.34) {$Y$};}
\def\iifirst{%
 \iicross{0}{0}{insx}{insa}\iiwire{2}{0}{insx}\iiwire{3}{0}{insa}
 \iiwire{0}{.54}{insa}\iiwire{1}{.54}{insx}\iicross{2}{.54}{insx}{insa}
 \iiwire{0}{1.08}{insa}\iicross{1}{1.08}{insx}{insa}\iiwire{3}{1.08}{insx}}
\begin{scope}
 \iiframe
 \iiwire{0}{0}{insx}\iiwire{1}{0}{insa}\iicross{2}{0}{insx}{insa}
 \iiwire{0}{.54}{insx}\iicross{1}{.54}{insa}{insa}\iiwire{3}{.54}{insx}
 \iicross{0}{1.08}{insx}{insa}\iiwire{2}{1.08}{insa}\iiwire{3}{1.08}{insx}
 \iiwire{0}{1.62}{insa}\iicross{1}{1.62}{insx}{insa}\iiwire{3}{1.62}{insx}
\end{scope}
\node at (4.04,1.18) {\large $=$};
\begin{scope}[shift={(5.08,0)}]
 \iiframe\iifirst
 \iicross{0}{1.62}{insa}{insa}\iiwire{2}{1.62}{insx}\iiwire{3}{1.62}{insx}
\end{scope}
\node at (9.12,1.18) {\large $=$};
\begin{scope}[shift={(10.16,0)}]
 \iiframe\iifirst
 \iiwire{0}{1.62}{insa}\iiwire{1}{1.62}{insa}
 \iiwire{2}{1.62}{insx}\iiwire{3}{1.62}{insx}
\end{scope}
\end{tikzpicture}}

\begin{document}

\title[Ribbon graph integrality and Frobenius divisibility]{Integrality of ribbon graphs and Frobenius divisibility in spherical fusion categories}
\author[]{Wentao Zhao}
\address{School of Mathematics, Shanghai University of Finance and Economics, Shanghai, China}
\email{2025213182@stu.sufe.edu.cn}
\date{}

\begin{abstract}
We prove an integrality theorem for closed ribbon graphs in modular categories whose vertices are supplied by a connected braided commutative algebra with trivial twist and a normalized nondegenerate symmetric Frobenius pairing. The proof extends integrality from framed links to graphs with multiplication and duality coupons. It combines an analytic argument for braid monodromy, based on spectral differentials and collisions of marked points, with a valuation on morphism spaces. A linear independence argument in the reduction forces strict positive valuation for an iterate of a positively rescaled multiplication; a spanning-tree and trace-power argument then eliminates the possible denominators in closed graph evaluations. As an application, two lifted unit projections in the Drinfeld center yield a trace formula for Frobenius divisibility in spherical fusion categories, relating the global dimension to the categorical dimensions of simple objects.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}
All fusion categories have an algebraically closed ground field of characteristic zero unless we specify a fiber or a field of definition. Throughout, $\Zbar$ denotes the ring of algebraic integers.

The integrality of evaluations of closed diagrams is an arithmetic property of a ribbon category. For framed links, the problem concerns the structural morphisms of the category. Allowing multiplication coupons of an algebra object introduces further morphisms and, with them, a possible new source of denominators. The purpose of this paper is to establish an integrality theorem for such graphs and to use it to obtain divisibility results for spherical fusion categories.

Our first main result concerns normalized connected symmetric Frobenius algebras. We state it over $\overline{\mathbb Q}$, with the algebraic models used in the proof.
\begin{theorem}\label{thm:graph}
Let $\B$ be a modular category over $\overline{\mathbb Q}$. Let $A$ be a braided commutative associative algebra with multiplication $m$ and unit $\eta$, such that $\Hom_\B(\one,A)$ is spanned by $\eta$ and the twist of $A$ is trivial. Suppose that $e:A\to\one$ satisfies $e\eta=1$ and that $b=e m$ is a nondegenerate pivotally symmetric pairing with inverse copairing $C$. Every closed ribbon diagram whose additional coupons are drawn from $m,\eta,e,b,C$ and whose connections respect the formal strand labels has evaluation in $\Zbar$.
\end{theorem}

The central step is a strict valuation-growth theorem for iterated multiplication (Theorem~\ref{thm:decay}). We construct a valuation $w$ on morphism spaces, compatible with composition and tensor product, for which the reduction preserves the dimensions of the original morphism spaces. For a positively rescaled multiplication $M=\alpha m$ of nonnegative value, the theorem forces $w(M^{[r]})>0$ for some $r\ge2$ under the hypotheses of Section~\ref{sec:graphs}. The proof uses independence of insertion operators in the reduction: otherwise, writing $a=\FP(A)$, one obtains $na^{n-1}\le a^{n+1}$ for every $n\ge1$. This contradicts the finiteness of $a$. The spanning-tree and trace-power construction converts this strict inequality into integrality of closed graphs, uniformly in the number of structural crossings.

The recent preprint of Burciu and Palcoux~\cite{BP} addresses Frobenius divisibility for complex fusion categories and their module categories. The distinguishing feature of the present approach is the passage from braid integrality to integrality of diagrams with algebra vertices, before any dimension ratio is introduced. Braid integrality is obtained by an analytic argument with spectral differentials and marked-point collisions rather than by cohomological rigidity. Denominators are eliminated by strict valuation growth of iterated multiplication and a spanning-tree and trace-power argument rather than by a weighted determinant estimate on multiplicity spaces. The resulting integrality theorem concerns a modular category and a normalized algebra object, not only the canonical algebra of a Drinfeld center. Frobenius divisibility is thus a particular application of the diagrammatic integrality theorem.

For a spherical fusion category $\C$, put
\[
 d_X=\dim_\C X,\qquad D=\Dim(\C)=\sum_{X\in\Irr\C}d_X^2.
\]
Kaplansky's sixth conjecture \cite{Kap} concerns divisibility of simple-module dimensions for finite-dimensional semisimple Hopf algebras. The corresponding divisibility question for spherical fusion categories concerns the ratios of the global dimension to the categorical dimensions of simple objects; see \cite{ENO3} and \cite[\S1]{Bu}. We use this question as an application of the diagrammatic method in Theorem~\ref{thm:graph}.
\begin{theorem}\label{thm:main}
For every spherical fusion category $\C$ and every simple object $X$ of $\C$,
\[
                           D/d_X\in\Zbar.
\]
\end{theorem}
The application uses the canonical algebra $I(\one)$ in the Drinfeld center and two lifted unit projections. Their composite induces an endomorphism on an ordinary multiplicity space whose power traces have the form
\[
 \operatorname{tr}(T_{[U]}^n)=\sum_{Y\in\Irr\C}[FU:Y]^4
                   \left(\frac{D}{d_Y}\right)^{2n}.
\]
The coefficients are nonnegative integers. Graph integrality, together with a power-sum argument, forces the nonzero eigenvalues to be integral at every finite place. In a weakly integral fusion category the canonical positive spherical structure exists by \cite[Propositions 8.23--8.24]{ENO}. In particular, in an integral fusion category one obtains the ordinary integer divisibility $\FP(X)\mid\FP(\C)$. This includes semisimple quasi-Hopf algebras, since the underlying vector space dimension is a positive dimension function.

Section~\ref{sec:analytic} proves braid monodromy and framed-link integrality using spectral differentials and marked-point collisions. Section~\ref{sec:tests} constructs the valuation on morphism spaces. Section~\ref{sec:graphs} proves strict valuation growth and Theorem~\ref{thm:graph}. Section~\ref{sec:application} establishes the double unit-projection trace formula and derives Theorem~\ref{thm:main}.

We write $XY=X\otimes Y$, suppress the canonical coherence isomorphisms and compose maps from right to left. Our left and right duality maps are
\[
\begin{array}{ll}
 \ev_X:X^*X\to\one,&\coev_X:\one\to XX^*,\\
 \rev_X:XX^*\to\one,&\rcoev_X:\one\to X^*X .
\end{array}
\]
In a pivotal category we identify $X^{**}$ with $X$. We use $\Tr$ for the categorical trace and $\operatorname{tr}$ for the ordinary matrix trace. For a simple object $Y$ we write $[V:Y]=\dim\Hom(Y,V)$.

By \cite[Theorem 2.30 and the following paragraph]{ENO}, the underlying fusion category has a model over a number field. The center of this model splits after a finite extension. Indeed the central monad is given by a finite direct sum and its module category is presented by a finite-dimensional algebra. The decomposition of the free generator and its matrix units can be chosen over a finite extension in characteristic zero.

A braiding on a split category is also algebraic. Each of its simple objects becomes a simple object of the center, since endomorphisms in the center form a subspace of its endomorphisms downstairs. The lift has only finitely many possibilities up to isomorphism, and scalar isomorphisms downstairs cannot change a half-braiding. Its defining equations are finite.

Pivotal structures satisfy finitely many equations over the field of definition. Two solutions differ by a tensor automorphism of the identity, with scalars $s_X$ on simples satisfying
\[
 [X^{\otimes n}:Y]>0\quad\Longrightarrow\quad s_Y=s_X^n .
\]
For each $n$ some $Y$ occurs in $X^{\otimes n}$, so $\{s_X^n:n\ge1\}\subseteq\{s_Y:Y\in\Irr\C\}$. In particular $s_X$ is a root of unity of order at most $|\Irr\C|$. The pivotal equations consequently have only finitely many solutions, all algebraic. Enlarge the number field to include the chosen dualities, splittings and maps.

In a spherical fusion category the dimension character exhibits $d_X$ as an eigenvalue of an integer matrix. Indeed, with $N_X=([XY:Z])_{Y,Z}$ and $\boldsymbol d=(d_Y)_Y$ a column vector,
\[
 (N_X\boldsymbol d)_Y=\sum_Z[XY:Z]d_Z=d_Xd_Y .
\]
Thus $d_X\in\Zbar$. Rigidity, simplicity and the multiplicity one of $\one$ in $XX^*$ give $d_X\ne0$. Also $D\ne0$ by \cite[Theorem 2.3]{ENO}.

Fix an extension of a finite place $v$ to the algebraic closure, with $v(p)=1$ and $v(0)=+\infty$. An algebraic number is integral if and only if its valuation is nonnegative at every finite place.

\section{Integral braid monodromy and framed links}\label{sec:analytic}
In this section $\B$ is any ribbon fusion category in characteristic zero. We work over a finite extension $K_0/\Q_p$ containing all the chosen skeletal data. We compare spectral tensors under holomorphic pullback between compact varieties.

\begin{proposition}\label{prop:links}
For a tuple of simple objects and any simple output, the pure braid action on the corresponding multiplicity space preserves a full lattice. In particular the following holds at every finite place,
\begin{equation}\label{eq:link}
 v\big(\text{evaluation of any simple-colored framed link in }\B\big)\ge0 .
\end{equation}
\end{proposition}

Use $|x|=p^{-v(x)}$ on $K_0$. Let $V$ be a semisimple $K_0$-local system on a smooth connected complex projective variety $X$. We use a continuous non-Archimedean norm $N$ on $V$ with two properties.
\begin{enumerate}
\item In a flat trivialization it is locally Lipschitz as a map into the enlarged building of $\GL_r(K_0)$, where $r=\rank V$.
\item Off a closed set of real Hausdorff codimension at least two, there is locally a flat orthogonal basis $e_1,\ldots,e_r$ in which all $\log N(e_i)$ are pluriharmonic. Orthogonality means $N(\sum a_i e_i)=\max_i |a_i|N(e_i)$.
\end{enumerate}
It suffices to construct the norm for an irreducible local system of positive rank $r$. Let $\mathscr N$ denote the space of norms on $K_0^r$. Since $K_0$ is a local field, all such norms are diagonalizable, and any two norms have a common orthogonal basis $(e_i)$. Equip $\mathscr N$ with the metric
\[
 d_2(N,N')^2=\sum_{i=1}^r\left(\log\frac{N(e_i)}{N'(e_i)}\right)^2.
\]
This is the Euclidean metric on the enlarged Bruhat--Tits building of $\GL_r(K_0)$; see \cite[Lemma 1.12, Proposition 1.14, Theorem 3.1 and Example 3.2]{BE}. It is a proper complete CAT(0) space by \cite[Proposition 1.8 and Corollary 3.3]{BE}. Let $\Delta_0$ be the reduced building, whose points are norm classes modulo positive real scaling. Fix a nonzero determinant vector $d\in\bigwedge^r K_0^r$ and put $s(N)=r^{-1/2}\log N_{\det}(d)$. In a common orthogonal basis, separating the mean of the log weight differences from their deviations gives the metric product
\[
 \mathscr N\simeq\Delta_0\times\mathbb R,\qquad
 d_2(N,N')^2=d_{\Delta_0}([N],[N'])^2+|s(N)-s(N')|^2.
\]
The action $(gN)(u)=N(g^{-1}u)$ translates $s$ by $-r^{-1/2}\log|\det g|$.

Let $\rho$ be the monodromy of this irreducible local system. We verify properness of its action on $\Delta_0$ in the sense of \cite[\S2.1]{KS}. Write $\Gamma=\pi_1 X$, fix a nonempty finite symmetric generating set $S$ of $\Gamma$, and use $g$ also for $\rho(g)$. If a simultaneous displacement sublevel set were unbounded, for some $C$ there would be a sequence satisfying
\[
 d_{\Delta_0}([N_j],[N_0])\longrightarrow\infty,
 \qquad \max_{g\in S}d_{\Delta_0}([N_j],g[N_j])\le C,
\]
where $N_0$ is the standard maximum norm. The product formula and the inequality $d_\infty\le d_2$, where $d_\infty(N,N')=\sup_{u\ne0}|\log(N(u)/N'(u))|$, give
\[
 e^{-C_1}N_j(u)\le N_j(gu)\le e^{C_1}N_j(u)
 \quad(g\in S),\qquad
 C_1^2=C^2+r^{-1}\max_{g\in S}\bigl(\log|\det g|\bigr)^2.
\]
Normalize the representatives using the standard basis $(a_i)$ of $N_0$, so that
\[
 \sup_{u\ne0}\frac{N_j(u)}{N_0(u)}=\max_i N_j(a_i)=1,
 \qquad N_j\le N_0.
\]
After passing to a subsequence,
\[
 \min_{N_0(u)=1}N_j(u)\longrightarrow0;
\]
otherwise the metric $d_\infty(N_j,N_0)$, hence $d_2(N_j,N_0)$, would stay bounded along a subsequence. On the compact unit ball the functions $N_j$ satisfy
\[
 0\le N_j(u)\le1,\qquad |N_j(u)-N_j(v)|\le N_0(u-v).
\]
By Arzel\`a--Ascoli a subsequence converges uniformly there, and by homogeneity its limit extends to a seminorm $N_\infty$ on $K_0^r$. By compactness of the unit sphere a subsequence of the minimizing vectors $u_j$ converges to a unit vector $u$. Thus
\[
 N_\infty(u)=0,\qquad N_0(u)=1,\qquad \max_i N_\infty(a_i)=1.
\]
Passing to the limit in the displacement inequalities gives $N_\infty(gu)\le e^{C_1}N_\infty(u)$ for every $g\in S$ and every $u$. Hence $0\subsetneq\ker N_\infty\subsetneq K_0^r$ is $\Gamma$-invariant, contradicting irreducibility.

A smooth projective $X$ is compact K\"ahler. A finite-energy equivariant map to $\Delta_0$ is obtained by extending equivariantly over a lifted finite triangulation using geodesic cones. Korevaar--Schoen~\cite[Theorem 2.1.3]{KS} now gives an equivariant Lipschitz harmonic map to $\Delta_0$. In rank one take the constant map to the point $\Delta_0$. Euclidean buildings are $F$-connected in the sense of Gromov--Schoen; their Theorems 6.4 and 7.3 in \cite{GS} give the Hausdorff codimension bound for the singular set and pluriharmonicity on the regular set. There the map is locally contained in an apartment.

For the scalar coordinate, let $\beta$ be the real harmonic one-form on $X$ representing the homomorphism $g\mapsto-r^{-1/2}\log|\det\rho(g)|$. Its primitive $s$ on the universal cover satisfies
\[
 ds=\widetilde\beta,\qquad \partial\bar\partial s=0,\qquad
 s(gx)-s(x)=-r^{-1/2}\log|\det\rho(g)|.
\]
Pluriharmonicity follows from the K\"ahler decomposition. The product of this scalar map with the reduced harmonic map gives the desired norm on the irreducible summand. Its apartment coordinates are the log weights. Orthogonal sums over the irreducible summands give a norm on $V$, with exceptional set the union of their exceptional sets.

The metric inequality $d_\infty\le d_2$ also shows that the logarithm of the norm of each fixed nonzero vector is locally Lipschitz. On a regular neighborhood put
\[
 \omega_i=\partial\log N(e_i),\qquad
 P_N(T)=\prod_i (T-\omega_i),\qquad
 H_m(N)=\sum_i\omega_i^{\odot m}\quad(m\ge1).
\]
These expressions are in the symmetric algebra of holomorphic cotangent vectors. In rank zero use $P_N=1$ and $H_m=0$.
Let $(b_j)$ be a flat orthogonal basis on a neighborhood and $(e_i)$ a flat basis orthogonal at a point $x$ of that neighborhood. Write $e_i=\sum_j a_{ji}b_j$ and $A=(a_{ji})$. At $x$ the determinant norm and the ultrametric inequality give
\[
 \begin{aligned}
 \prod_i N(e_i)
 &=|\det A|\prod_j N(b_j)\\
 &\le\max_{\sigma\in S_r}\prod_i\bigl(|a_{\sigma(i),i}|N(b_{\sigma(i)})\bigr)
 \le\prod_i N(e_i).
 \end{aligned}
\]
For a maximizing permutation $\sigma$, equality must hold in every column. Thus
\[
 \log N(e_i)-\log|a_{\sigma(i),i}|-\log N(b_{\sigma(i)})\ge0
\]
with equality at $x$. If $\log N(e_i)$ is differentiable at $x$, the two log norms have the same differential there. In particular the spectral roots and their multiplicities are independent of the regular basis.

In real dimension $d$, let $\Sigma$ be a closed set of Hausdorff dimension at most $d-2$. On a compact neighborhood of the support of a test form, cover $\Sigma$ by finitely many balls of radii $r_i<\epsilon$ with $\sum_i r_i^{d-1}<\epsilon$. A product $\chi_\epsilon$ of smooth cutoffs, zero near $\Sigma$ and one outside the doubled balls, satisfies
\[
 0\le\chi_\epsilon\le1,\qquad
 \int |\nabla\chi_\epsilon|\le C\sum_i r_i^{d-1},\qquad
 \int(1-\chi_\epsilon)\le C\sum_i r_i^d.
\]
If $h$ is locally bounded and holomorphic off $\Sigma$, integration by parts against a compactly supported test form $\phi$ of complementary degree gives
\[
 \left|\int \chi_\epsilon h\,\bar\partial\phi\right|
 =\left|\int h\,\bar\partial\chi_\epsilon\wedge\phi\right|
 \le C_{h,\phi}\int|\nabla\chi_\epsilon|\longrightarrow0.
\]
Hence $\bar\partial h=0$ distributionally. If $u$ is locally Lipschitz and plurisubharmonic off $\Sigma$, test $i\partial\bar\partial u$ against $\chi_\epsilon\phi$ for a positive test form $\phi$. Integrating by parts once, the difference from testing against $\phi$ is bounded in absolute value by
\[
 C_{u,\phi}\left(\int(1-\chi_\epsilon)+\int|\nabla\chi_\epsilon|\right)
 \longrightarrow0,
\]
since the weak first derivatives of $u$ are locally bounded. Thus $i\partial\bar\partial u\ge0$ across $\Sigma$.
The coefficients of $P_N$ are locally bounded by the Lipschitz bound for the norm map and extend as holomorphic symmetric differentials. The power sums extend by Newton identities. In a regular flat orthogonal basis, a nonzero flat vector $v=\sum_i a_i e_i$ satisfies
\[
 \log N(v)=\max_{i:a_i\ne0}\{\log|a_i|+\log N(e_i)\},
 \qquad i\partial\bar\partial\log N(v)\ge0 .
\]
The inequality extends across the exceptional set by the removability argument.

Let $f:Y\to X$ be a holomorphic map between smooth connected complex projective varieties, with $W=f^*V$ semisimple. Choose $N'$ on $W$ independently with the two properties above. We prove
\begin{equation}\label{eq:pullback}
                             P_{N'}=f^*P_N .
\end{equation}
Taking $f=\id$ gives independence of the norm. For constant systems the logarithms of the norms of flat nonzero vectors are constant by compactness and plurisubharmonicity, covering in particular zero-dimensional bases.
Take compatible local flat trivializations on $X$ and $Y$. Identify both fibers with the same vector space and consider on the product of the two charts
\[
 L_j(x,y)=\log\sup_{w\ne0}
     \frac{N_j(x,w)}{N'_j(y,w)},\qquad L_0=0 ,
\]
where the subscript denotes the induced norm on the $j$-th exterior power. Changes of logarithmic exterior norms are bounded by $j$ times the building distance. Thus these functions are locally Lipschitz. Where both norms are regular, take flat orthogonal bases $(a_i)$ for $N'$ and $(b_i)$ for $N$. Write $a_I=\sum_J A_{JI}b_J$ in the exterior bases. The supremum is attained on an $a_I$ by orthogonality of the denominator basis, giving
\[
 L_j=\max_{I,J:\,A_{JI}\ne0}
 \left(\log|A_{JI}|+\sum_{\nu\in J}\log N(b_\nu)
                        -\sum_{\nu\in I}\log N'(a_\nu)\right).
\]
This is plurisubharmonic. The product of either exceptional set with the other chart still has real codimension at least two. Removability gives plurisubharmonicity on the product. Restriction to $(f(y),y)$ gives globally defined plurisubharmonic functions on $Y$, hence constants. This remains valid when $f(Y)$ is contained in the exceptional set of $N$.

At $y$ order a simultaneous orthogonal basis $(e_i)$ so that the numbers $\rho_i=\log\big(N(f(y),e_i)/N'(y,e_i)\big)$ decrease. The exterior basis gives
\[
 L_j(f(y),y)=\max_{|I|=j}\sum_{i\in I}\rho_i=\sum_{i=1}^j\rho_i,
 \qquad \rho_j=(L_j-L_{j-1})(f(y),y).
\]
Thus the ordered list is independent of $y$.
On a regular chart $U_0$ for $N'$ take a countable dense family of flat bases $(\mathcal E_k)_{k\ge1}$. Matrices sufficiently close to the identity preserve both weighted maximum norms at a fixed point. Thus, writing $S_k$ for the closed locus where $\mathcal E_k$ is orthogonal for both $f^*N$ and $N'$, we have
\[
 U_0=\bigcup_{k\ge1}S_k.
\]
By Baire's theorem some $S_k$ contains a nonempty connected open set $U$. In this flat basis $(e_i)$, each function $\log(N(f(y),e_i)/N'(y,e_i))$ is continuous on $U$ with values in the fixed finite set $\{\rho_1,\ldots,\rho_r\}$, hence constant.
In this basis put $u_i=\log N'(e_i)$. Each $u_i$ is plurisubharmonic, while their sum differs by a determinant constant from the pluriharmonic sum in the original regular basis. Hence
\[
 i\partial\bar\partial u_j\ge0,\qquad
 \sum_j i\partial\bar\partial u_j=0
 \quad\Longrightarrow\quad i\partial\bar\partial u_j=0\quad\text{for all }j .
\]
The log weights of $f^*N$ on $U$ differ from the $u_i$ by constants, so they are pluriharmonic and give the same spectral roots.

To identify the polynomial with $f^*P_N$, shrink $U$ to a coordinate ball with image relatively compact in a target chart. Take local translations $f_\nu=f+\epsilon_\nu$ tending to $f$ such that each $f_\nu$ maps almost every point to the regular locus of $N$. This is possible by Fubini's theorem. A compact family of norms on $K_0^r$ has a finite list of flat bases such that each norm admits one of them as an orthogonal basis. Indeed, simultaneously diagonalize with the standard maximum norm and normalize the vectors to standard norm one. The basis matrix is in $\GL_r(\OO_{K_0})$, and the weights are in a fixed compact positive interval. Write $N_{\boldsymbol t}(x)=\max_i t_i|x_i|$, with $0<a\le t_i\le b$. Choose $k$ with $|\varpi|^k b/a<1$. For $H\in\varpi^k M_r(\OO_{K_0})$,
\[
 N_{\boldsymbol t}(Hx)\le |\varpi|^k(b/a)N_{\boldsymbol t}(x)
 < N_{\boldsymbol t}(x)\quad (x\ne0).
\]
Thus $N_{\boldsymbol t}((1+H)x)=N_{\boldsymbol t}(x)$. Representatives of the finite quotient $\GL_r(\OO_{K_0})/(1+\varpi^k M_r(\OO_{K_0}))$ give the finite list.

For each basis vector $e$ in this list, the functions $u_\nu=\log N(f_\nu,e)$ converge locally uniformly to $u=\log N(f,e)$. They are locally Lipschitz and subharmonic. Their gradients converge in $L^2_{\rm loc}$. In fact for $a_\nu=u_\nu-u$ and a smooth nonnegative compactly supported cutoff $\xi$,
\[
 \int \xi|\nabla a_\nu|^2
   =\tfrac12\int a_\nu^2\Delta\xi-\int\xi a_\nu\,d(\Delta a_\nu).
\]
Local mollification justifies the identity. On $K_\xi=\operatorname{supp}\xi$, testing against a second cutoff gives a uniform mass bound for the positive measures $\Delta u_\nu$ and $\Delta u$. Thus, with $\epsilon_\nu=\sup_{K_\xi}|a_\nu|$,
\[
 0\le\int \xi|\nabla a_\nu|^2
 \le \tfrac12\|\Delta\xi\|_1\epsilon_\nu^2
   +\|\xi\|_\infty\epsilon_\nu(\Delta u_\nu+\Delta u)(K_\xi)
 \longrightarrow0 .
\]
Take a common subsequence along which all these gradients converge almost everywhere.
At a point $y$ where differentiability, convergence and regularity of the translated images all hold, choose a further subsequence with the same basis $(e_i)$ from the finite list orthogonal at $y$. It remains orthogonal for the limiting norm at $y$. Write $u_{\nu,i}=\log N(f_\nu,e_i)$ and $u_i=\log N(f,e_i)$. Pointwise matching of the roots gives
\[
 (f_\nu^*P_N)_y(T)=\prod_i(T-\partial u_{\nu,i}(y))
 \longrightarrow \prod_i(T-\partial u_i(y))=(P_{N'})_y(T).
\]
Holomorphicity of the extended coefficients also gives convergence to $(f^*P_N)_y$. This proves \eqref{eq:pullback} almost everywhere on $U$ and hence everywhere by holomorphic continuation.

Write $H_m(V)$ for the intrinsic spectral power sums. They are additive for direct sums by taking orthogonal sums, and commute with the pullbacks just considered. If they vanish for every $m\ge1$, Newton identities give $P_N(T)=T^{\rank V}$. The individual roots then vanish on the regular locus. For each nonzero flat vector its logarithmic norm is locally Lipschitz with zero differential almost everywhere, hence locally constant. Monodromy fixes a norm and is bounded. For the monodromy group $\Gamma$ and a standard lattice $\Lambda_0$, boundedness gives an integer $b\ge0$ such that
\[
 \Lambda_0\subseteq\Lambda:=\sum_{g\in\Gamma}g\Lambda_0
 \subseteq\varpi^{-b}\Lambda_0,\qquad g\Lambda=\Lambda\quad(g\in\Gamma),
\]
where $\varpi$ is a uniformizer of $K_0$. Thus $\Lambda$ is a stable full lattice.

Godfard~\cite{Godfard} proves semisimplicity of the braid representations below. We extend the pullback identity to arbitrary local systems by semisimplification. For any local system $V$ put $P_V=P_{V^{\rm ss}}$, taking the direct sum of the composition factors, and define $H_m$ accordingly. For every $f$ as above we have
\begin{equation}\label{eq:graded}
                   P_{(f^*V)^{\rm ss}}=f^*P_{V^{\rm ss}} .
\end{equation}
Since pullback is exact, $f^*V$ and $f^*(V^{\rm ss})$ have isomorphic semisimplifications. It suffices to take $V$ semisimple and allow $W=f^*V$ to have extensions.
Write $M=f^*N$ and take a flat composition series $0=W_0\subset W_1\subset\cdots\subset W_s=W$. The logarithmic norm of a nonzero flat local section of any exterior power is locally Lipschitz and plurisubharmonic. Indeed on the regular part of $X$ it is a finite maximum of pluriharmonic functions. Use the exterior Lipschitz bound and removability on $X$, then pull back by $f$. Let $D_i=\det W_i$ and let $N_{D_i}$ be a harmonic line norm. For a local nonzero flat section $\xi_i$ the function
\[
 \log\frac{M_{\rank W_i}(\xi_i)}{N_{D_i}(\xi_i)}
\]
is globally plurisubharmonic and thus constant on the compact base. Consequently $\log M_{\rank W_i}(\xi_i)$ is pluriharmonic.

Give $Q_i=W_i/W_{i-1}$ the induced quotient norm $M_i$. Let $r=\rank W_{i-1}$ and choose a nonzero flat determinant vector $\xi\in\det W_{i-1}$. For a nonzero flat section $u\in\bigwedge^j Q_i$ choose any local flat lift $\widetilde u\in\bigwedge^j W_i$. Then
\[
 \log (M_i)_j(u)=\log M_{r+j}(\xi\wedge\widetilde u)-\log M_r(\xi).
\]
Use $\xi=1$ in rank zero. Wedging eliminates the dependence on the lift. The identity holds pointwise in an orthogonal basis adapted to the filtration, constructed as follows. Lift an orthogonal basis $(\bar e_j)$ of $Q_i$ by minimum-norm representatives $e_j$, which exist by local compactness in finite dimension. For $x=\sum_j a_je_j$ the quotient norm and the ultrametric inequality give
\[
 M_i(\bar x)=\max_j |a_j|M_i(\bar e_j)
 \le M(x)\le\max_j |a_j|M(e_j)=M_i(\bar x).
\]
For $u\in W_{i-1}$ this implies $M(u+x)=\max\{M(u),M(x)\}$: if $M(u)\le M(x)$ use the quotient lower bound, and otherwise use strict domination. Induction gives an orthogonal basis of $W$ adapted to the filtration. The displayed quotient formula is therefore valid, and its right hand side is locally Lipschitz and plurisubharmonic since the subtracted term is pluriharmonic.

Choose a norm $N'_i$ on each irreducible $Q_i$ by the compact construction. On its regular locus let $(a_I)$ be an orthogonal exterior basis for $(N'_i)_j$. Then
\[
 \log\sup_{u\ne0}\frac{(M_i)_j(u)}{(N'_i)_j(u)}
 =\max_I\bigl(\log(M_i)_j(a_I)-\log(N'_i)_j(a_I)\bigr).
\]
Each term subtracts a pluriharmonic function from a plurisubharmonic one. The preceding quotient formula gives a Lipschitz bound uniform in $u$. Removability and compactness therefore make the displayed function constant.
At each point simultaneously diagonalize $M_i,N'_i$ in the quotients and lift by minimum-norm representatives. The resulting flag-adapted basis is orthogonal for $M$. Applying the same perturbation and Baire argument to a countable dense family of flag-adapted bases gives a nonempty open set in the common regular locus of the $N'_i$ where one flat basis $(e_{ij})$ works. Write $\bar e_{ij}$ for the quotient vectors. Constancy of the relative spectra gives constants $c_{ij}$ with
\[
 \log M(e_{ij})=\log M_i(\bar e_{ij})
                =\log N'_i(\bar e_{ij})+c_{ij}.
\]
By the determinant-sum argument in the proof of \eqref{eq:pullback}, these weights are pluriharmonic. In this basis the spectral polynomial of $M$ is
\[
 \prod_{i,j}(T-\partial\log M(e_{ij}))=\prod_i P_{N'_i}(T).
\]
The local translation and gradient convergence argument in that proof identifies the left hand side with $f^*P_N$. Holomorphic continuation proves \eqref{eq:graded}.

Vanishing of the power sums gives bounded monodromy on the semisimplification. This implies boundedness on the original system since the fundamental group of the compact base is finitely generated. In block upper triangular coordinates write $\rho(g)=(g_{ij})_{i\le j}$ for a finite symmetric generating set $S$, and choose stable lattices $\Lambda_i$ for the diagonal blocks. Enlarge them successively from the last block to the first to arrange
\[
 g_{ij}\Lambda_j\subseteq\Lambda_i\quad(i<j,\ g\in S),
 \qquad g_{ii}\Lambda_i=\Lambda_i.
\]
At each step there are finitely many inclusions. Thus $\bigoplus_i\Lambda_i$ is stable under every generator and its inverse.

For simple objects $x_1,\ldots,x_n,a$ consider the representation of the pure braid group on
\[
                 V_{n,a}(\boldsymbol x)=
                      \Hom_\B(a,x_1\otimes\cdots\otimes x_n).
\]
We apply the pullback identity \eqref{eq:graded} to the semisimplifications of these representations.
For $n\ge2$ put $M_n=\mathcal M_{0,n+1}$ and $X_n=\overline{\mathcal M}_{0,n+1}$, with the last point at infinity. Normalizing two affine labels to $0,1$ splits the ordered configuration space as $M_n$ times the complex affine group. The extra fundamental group factor acts by full twists. Choose one positive integer $L$ divisible by the orders of all simple twists, using Vafa's theorem~\cite[Chapter 8]{EGNO}. For a contiguous block $I$ put $X_I=\bigotimes_{i\in I}x_i$. On each simple summand $b$ of $X_I$, balancing gives the full twist
\[
 \left.\mathrm{FT}_I\right|_b=
 \frac{\theta_b}{\prod_{i\in I}\theta_{x_i}}\,\id_b,
 \qquad \mathrm{FT}_I^L=\id_{X_I},
\]
where the twists of simple objects are written as scalars. A boundary meridian rotates the cluster on the side away from infinity, up to conjugation and a possible global twist from the choice of section. The global twist is central. Thus the same $L$ works for all meridians at all arities, and the normalized image has finite index in the original image.

Normalize $X_n$ after adjoining the $L$-th roots of all ordered cross ratios to its function field. This finite Galois cover $\widehat X_n$ is unramified over $M_n$ and is smooth projective. Indeed, take the smoothing parameters $q_e$ of a stable tree. Every cross ratio $r$ is locally of the form
\[
 r=u_r\prod_e q_e^{n_e(r)},\qquad n_e(r)\in\mathbb Z,
\]
since its divisor is supported on the normal crossing boundary and $u_r$ is a unit. For each edge $e$ choose two leaves at each end in distinct other branches. After forgetting all other leaves both endpoints stay stable, and exactly that edge separates the chosen pairs. The cross ratio $r_e$ vanishing on the corresponding four-point boundary satisfies $r_e=u_e q_e$ by the node smoothing equation; see also~\cite[\S2, especially Theorem 2.21, Corollary 2.27 and Lemma 2.28]{Brown}. Taking roots of the analytic units on a small polydisk gives, on each branch,
\[
 w_e^L=q_e,\qquad r^{1/L}=u_r^{1/L}\prod_e w_e^{n_e(r)}.
\]
Thus each local normalization branch is the polydisk with the independent coordinates $w_e$ and the unchanged tangential coordinates. The lifted meridians act trivially. The local system extends to the compact cover because the open fundamental group surjects on that of the compactification with kernel normally generated by these meridians.

Equivalently we adjoin the $L$-th roots of all finite differences in the chosen affine section. Cross ratios are products of differences and their inverses. Conversely, $z_a$, $1-z_a$ and $1-z_b/z_a$ are cross ratios in the normalized coordinates, and
\[
 z_a-z_b=z_a(1-z_b/z_a).
\]
For a lifted loop $\gamma$, the winding number of each difference is divisible by $L$:
\[
 \frac1{2\pi i}\int_\gamma d\log(z_a-z_b)\in L\mathbb Z.
\]
The scale factor of a change of normalization is the reciprocal of such a difference. Thus its global twist discrepancy acts trivially. The compact construction gives deck-invariant $H_m$, descending over $M_n$ to symmetric differentials $h_{n,a}^m(\boldsymbol x)$. Simultaneously permuting labels and points gives equivariance by braid conjugation. In arity two the base is a point.

In a normal coordinate $w^L=q$, a local term with $b$ normal differentials satisfies
\[
 w^a(dw)^{\odot b}=L^{-b}w^{a+b}(dq/q)^{\odot b},\qquad a,b\ge0.
\]
Deck invariance forces $L\mid a+b$. For $b>0$ the coefficient then contains $q^{(a+b)/L}$ with $(a+b)/L\ge1$. Applying this in each normal direction gives a logarithmic extension whose tangential restriction agrees with ordinary restriction upstairs.

For $n\ge3$ let $D_{ij}^{\circ}\simeq M_{n-1}$ be the open boundary stratum with $i,j$ on a three-point tail. We have the tangential restriction formula
\begin{equation}\label{eq:collision}
 \left.h_{n,a}^m(\boldsymbol x)\right|_{D_{ij}^{\circ}}
       =\sum_b [x_i\otimes x_j:b]\,
                     h_{n-1,a}^m(\boldsymbol x_{ij\to b}).
\end{equation}
In arity three both sides vanish. Otherwise normalize using two affine labels different from $i,j$. Keep the coordinate $z_i$ of the fused point and set $q=z_j-z_i$. Use the punctured neighborhood
\[
 0<|q|<\tfrac1{10}\min_{b\ne i,j}|z_i-z_b|.
\]
Radial rescaling identifies it topologically with $M_{n-1}$ times a punctured disk. Apart from $q$ and changes of sign, the new differences satisfy
\[
 z_j-z_b=(z_i-z_b)\left(1+\frac{q}{z_i-z_b}\right),
 \qquad \left|\frac{q}{z_i-z_b}\right|<\tfrac1{10}.
\]
The second factor has a single-valued $L$-th root there, equal to one at $q=0$. Thus on each connected branch the additional root is $w^L=q$. Filling the disk identifies the boundary branch over the open stratum with the lower cover. This identification extends to the compactifications. Indeed the forgetful morphism dropping $j$ lifts to $\widehat X_n\to\widehat X_{n-1}$ by normality of the source and the inclusion of all the lower cross ratio roots in the upper function field. On the closure of each such boundary branch the map is finite, since the projection is finite and the downstairs closed divisor $D_{ij}$ maps isomorphically to $X_{n-1}$. It is birational by the identification over the open stratum. Writing $\widehat D$ for the closure of the chosen branch, normality of the target gives
\[
 \widehat D\longrightarrow\widehat X_{n-1}
 \quad\text{finite and birational}\quad\Longrightarrow\quad
 \widehat D\simeq\widehat X_{n-1}.
\]

Use a section with $q$ small and positive real and take its positive real root. Base loops double the fused strand with constant relative direction. The lifted normal meridian supplies the $L$-th power of the internal full twist and acts trivially. Consequently the restriction of the extended system is the doubled strand system. By naturality, decomposing $x_i\otimes x_j$ identifies the system on this boundary branch with
\[
 \bigoplus_b\Hom_\B(b,x_i\otimes x_j)\otimes
          V_{n-1,a}(\boldsymbol x_{ij\to b}).
\]
The first factors are constant because the doubled strand has no internal braiding. The isomorphism extends since the open fundamental group surjects onto the compact one. Equation~\eqref{eq:graded}, additivity and the tangential calculation give \eqref{eq:collision} on the lower cover, hence downstairs by the finite unramified surjection over the open stratum.

Fix $m\ge1$ and the output label $a$. Extend the tensors complex multilinearly to the complexified Grothendieck ring $R=\operatorname{Gr}(\B)\otimes_{\mathbb Z}\mathbb C$. In the orthonormal simple basis, its multiplication operators for simple labels satisfy
\[
 L_xL_y=L_yL_x,\qquad L_x^*=L_{x^*}.
\]
The second equality follows from rigidity. These commuting normal operators are simultaneously diagonalizable. Since the regular representation is faithful, $R$ is semisimple. In a primitive idempotent basis $(e_\mu)$ of $R$,
\[
 e_\mu e_\nu=\delta_{\mu\nu}e_\mu,\qquad
 \left.h_{n,a}^m(\ldots,e_\mu,\ldots,e_\nu,\ldots)\right|_{D_{ij}^{\circ}}
 =\delta_{\mu\nu}h_{n-1,a}^m(\ldots,e_\mu,\ldots).
\]

Pull back to ordered affine configurations and write a coefficient as
\[
 f_{\boldsymbol i}(\boldsymbol z)
 =h_{n,a}^m(\boldsymbol x)_{\boldsymbol z}
       (\partial_{z_{i_1}},\ldots,\partial_{z_{i_m}}),
 \qquad r_j=\#\{\ell:i_\ell=j\},
\]
where $h_{n,a}^m$ denotes the pulled-back tensor. Call $j$ active when $r_j>0$. A nonzero tensor has a nonzero coefficient of this form by the normalization section. Fix the other points and let $F(z)$ denote the coefficient as an inactive point of coordinate $z$ moves. At $q=z-z_j=0$ the logarithmic normal differential satisfies
\[
 (dq/q)(\partial_{z_j})=-1/q,\qquad
 (dq/q)(\partial_{z_b})=0\quad(b\ne j,\ z_b\ne z).
\]
Thus the logarithmic extension bounds the pole order by $r_j$. For $r_j=0$ the value is the tangential collision value. At infinity normalize two other finite points and use a normal parameter $1/z$ times a unit. Differentiation in the fixed coordinates creates no pole there. In the large arities used below $F$ is therefore meromorphic on $\mathbb P^1$ with
\[
 \operatorname{ord}_{z_j}F\ge-r_j,\qquad
 \operatorname{ord}_\infty F\ge0,\qquad
 \sum_j r_j=m .
\]
Let $c'$ be the corresponding coefficient with the moving point deleted. Suppose more than $m$ other inactive points carry the same primitive idempotent as the moving point. At each such $z_j$, equation~\eqref{eq:collision} and idempotence give $F(z_j)=c'$. Write $F=P/Q$ with $Q$ the product of the finite pole factors, counted with multiplicity. Regularity at infinity and the pole bound give
\[
 \deg P\le\deg Q\le m,\qquad
 (P-c'Q)(z_j)=0\ \text{at more than }m\text{ distinct points}.
\]
Since $\deg(P-c'Q)\le m$, these zeros imply $P=c'Q$, or $F(z)=c'$. The identity holds as the fixed points vary.

Suppose some tensor is nonzero. Duplicate idempotent labels until each occurring label has multiplicity at least $2m+3$. Tangential restriction recovers the preceding tensor at each step. Among nonzero coefficients satisfying these bounds choose $f$ with maximal number $d$ of distinct active indices. Duplicate an active point $z_i$ with a point $w$ of the same label. Let $r=r_i$ and let $F_s$ be the coefficient in which $s$ of its $r$ occurrences of $\partial_{z_i}$ are replaced by $\partial_w$. Symmetry makes the choice of slots immaterial. For $0<s<r$, the number of active indices is $d+1$, so maximality gives $F_s=0$. For either pure term one of the two points is inactive. The number of other inactive copies of its label is at least
\[
 (2m+3)-m-1=m+2>m.
\]
The deletion identity and permutation equivariance give
\[
 \lim_{w\to z_i}F_0=f=\lim_{w\to z_i}F_r,
 \qquad F_s=0\quad(0<s<r).
\]
Along the diagonal the tangent vector lifts to $\partial_{z_i}+\partial_w$. Equation~\eqref{eq:collision} therefore gives
\[
 f=\lim_{w\to z_i}\sum_{s=0}^r\binom rs F_s
  =\lim_{w\to z_i}(F_0+F_r)=2f,
\]
contradicting $f\ne0$.

\begin{proof}[Proof of Proposition~\ref{prop:links}]
All positive-degree power sums vanish on the open configuration space. Their pullbacks thus vanish on a dense open subset of the compact cover and hence everywhere on it. The compact comparison above gives bounded monodromy there. Passing back through the finite-index inclusions and the finite-order full twist gives a bounded pure braid image. The color-preserving braid group is a finite extension of the pure braid group, so it too preserves a full lattice on each multiplicity space.

Represent a colored framed link $\mathscr L$ as a braid closure, with framing correction $\zeta$ a root of unity. Let $B_a$ be the braid operator on $V_{n,a}(\boldsymbol x)$. In a lattice basis $B_a$ has integral entries. Decomposing the categorical trace gives
\[
 \begin{aligned}
 \langle\mathscr L\rangle
 &=\zeta\sum_a d_a\,\operatorname{tr}(B_a),\\
 v(\langle\mathscr L\rangle)
 &\ge\min_a\{v(d_a)+v(\operatorname{tr}(B_a))\}\ge0 .
 \end{aligned}
\]
For a single strand this follows directly from $v(\zeta)=0$ and $v(d_a)\ge0$.
\end{proof}

\section{Integral tests and valuations on morphism spaces}\label{sec:tests}
In this and the next section, $\B$ is an arbitrary modular category. We write $c=\Dim(\B)$, $d_i=\dim_\B(i)$, and fix a finite place $v$. Here $c$ is a nonzero algebraic integer, with $v(c)\ge0$.

\begin{lemma}\label{lem:power}
Let $\lambda_1,\dots,\lambda_h$ be distinct nonzero elements in a valued field and $a_j\ne0$. If, for every integer $n\ge1$,
\[
              v\left(\sum_j a_j\lambda_j^n\right)\ge n\rho-C
\]
with fixed real $\rho,C$, then $v(\lambda_j)\ge\rho$ for every $j$.
\end{lemma}
\begin{proof}
Put $s_n=\sum_j a_j\lambda_j^n$ and $V=(\lambda_j^i)_{0\le i<h,\,1\le j\le h}$. The $h$ consecutive sums starting at $n$ satisfy
\[
 (s_{n+i})_{0\le i<h}=V(a_j\lambda_j^n)_{1\le j\le h}.
\]
The bases are distinct, so $V$ is invertible. Reading row $j$ of $V^{-1}$ gives
\[
 \begin{aligned}
 v(a_j)+n v(\lambda_j)
 &\ge \min_{0\le i<h}\{v((V^{-1})_{ji})+v(s_{n+i})\}\\
 &\ge n\rho-C+\min_{0\le i<h}\{v((V^{-1})_{ji})+i\rho\}.
 \end{aligned}
\]
The last minimum is independent of $n$. Divide by $n$ and let $n\to\infty$.
\end{proof}

For a modular category $\B$ put $c=\Dim(\B)$. Let $L_i(Y)$ encircle $Y$ with an $i$-strand, using the partial trace of the double braiding. If $Q,V\in\B$ and $T\in\End_\B(V)$, put $T_{[Q]}(h)=T h$ on the ordinary vector space $\Hom_\B(Q,V)$.

\begin{lemma}\label{lem:block}
For every $n\ge1$, with $Y=VQ^*$,
\begin{equation}\label{eq:block}
  c\,\operatorname{tr}(T_{[Q]}^n)=
         \sum_{i\in\Irr\B}d_i\,\Tr_\B\big(L_i(Y)(T^n\otimes\id_{Q^*})\big).
\end{equation}
If each term under the sum has valuation at least $n\rho-C_0$ for all $n$, every nonzero eigenvalue of $T_{[Q]}$ has valuation at least $\rho$. These assertions persist after extension to an algebraically closed valued field of characteristic zero.
\end{lemma}
\begin{proof}
Let $S$ be the unnormalized Hopf link matrix. On a simple $j$ the operator $L_i$ acts by $S_{ij}/d_j$. Since $S_{\one i}=d_i$ and $S^2=c\,\mathsf C$ for the charge conjugation matrix $\mathsf C$ \cite[Chapter 8]{EGNO},
\[
 \sum_i d_i\frac{S_{ij}}{d_j}
 =\frac{(S^2)_{\one j}}{d_j}
 =c\,\delta_{j,\one}.
\]
Hence $\sum_i d_iL_i(Y)=cP_\one^\B(Y)$, where $P_\one^\B$ is the unit-isotypic projection. Bending a map $h:Q\to V$ gives
\[
 \widehat h=(h\otimes\id_{Q^*})\coev_Q,\qquad
 \widehat{T^n h}=(T^n\otimes\id_{Q^*})\widehat h .
\]
Since $\dim\one=1$, the categorical trace on the unit summand of $VQ^*$ is the ordinary trace on $\Hom_\B(\one,VQ^*)$. The preceding identities give \eqref{eq:block}.

For distinct nonzero eigenvalues $\lambda$ of $T_{[Q]}$, let $m_\lambda$ denote their algebraic multiplicities. By \eqref{eq:block} and $v(d_i)\ge0$,
\[
 v\left(\sum_\lambda c\,m_\lambda\lambda^n\right)
 =v\big(c\,\operatorname{tr}(T_{[Q]}^n)\big)\ge n\rho-C_0 .
\]
Each $c\,m_\lambda$ is nonzero in characteristic zero. Lemma~\ref{lem:power} applies.
\end{proof}
The factor $c$ in \eqref{eq:block} is independent of $n$.

Let $P_{\one}(W)$ denote the projection onto the sum of the copies of the tensor unit in $W\in\B$, and let $L_i(W)$ encircle $W$ by a strand labeled $i$, i.e.\ take the corresponding partial trace of the double braiding. Then
\begin{equation}\label{eq:kirby}
               cP_{\one}(W)=\sum_{i\in\Irr\B} d_i L_i(W).
\end{equation}
This is the unit projection identity used in Lemma~\ref{lem:block}.

Work with formal tensor words and their duals, permitting several names for the same object. A structural diagram uses the ribbon operations, including the two dualities, braidings with either sign, and twists. Fix finite lists of additional morphisms and strand colors. Assume that all closed diagrams built from the structural and designated morphisms have integral evaluations. By direct sum decomposition and naturality, a link reduces to a sum of simple-colored links. Auxiliary closed strands may carry any simple label.

For a word $W$ set $E_W=\Hom_\B(\one,W)$. The composition pairing identifies its linear dual with $\Hom_\B(W,\one)$. Call a morphism in $E_W$ a state and one in its dual a costate.
\begin{lemma}\label{lem:tests}
For any finite collection of closed diagrams with further state and costate slots, there exist, over a common finite extension, bases $(u_a^W)$ of the spaces $E_W$ such that all the diagrams are integral for all index choices when states are filled with $u_a^W$ and costates with $c v_a^W$. Here $v_a^W$ is the composition-dual basis. The numbers of the two kinds of slots can differ.
\end{lemma}
\begin{proof}
Choose initial bases. If the $j$-th diagram has state slots of types $W_{j,s}$ and costate slots of types $V_{j,t}$, its array belongs to the mixed tensor space
\[
 \bigotimes_s E_{W_{j,s}}^*\otimes\bigotimes_t E_{V_{j,t}}.
\]
The arrays together form a vector $x$ in the direct sum of these spaces. Changes of basis produce the orbit of $x$ under $G=\prod_W\GL(E_W)$. Consider a complete contraction of any number of copies of its constituent tensors, pairing slots for the same formal word. Write an open diagram $f:X\to Y$ in the form
\[
 f=(v_f\otimes\id_Y)T_f(u_f\otimes\id_X),\qquad
        T_f:A_f X\longrightarrow B_f Y .
\]
Here $u_f$ is a tensor of test states, $v_f$ a tensor of scaled test costates and $T_f$ uses only structural and designated morphisms. Use empty lists for an ordinary generator and an identity middle map for a single test. For $g:Y\to Z$ the composite has middle map
\[
 T_{gf}=(\id_{B_f}\otimes T_g)
 (c_{A_g,B_f}\otimes\id_Y)(\id_{A_g}\otimes T_f)
\]
with states $u_g\otimes u_f$ and costates $v_f\otimes v_g$. For $g:X'\to Y'$ the tensor product has middle map
\[
 T_{f\otimes g}=
 (\id_{B_f}\otimes c_{Y,B_g}\otimes\id_{Y'})
 (T_f\otimes T_g)
 (\id_{A_f}\otimes c_{A_g,X}\otimes\id_{X'})
\]
with states $u_f\otimes u_g$ and costates $v_f\otimes v_g$. Both identities follow by naturality with a map out of or into the tensor unit. This proves the factorization by induction. The same naturality allows independent reordering of either list by adjoining braids to $T_f$. Juxtapose the closed diagrams under consideration, and align the two lists in the order of the contracted pairs. For each matched pair we have $\sum_a u_a^W\circ(c v_a^W)=cP_{\one}(W)$. The contraction of the resulting middle diagram $T$ on $\bigotimes_j W_j$ is therefore
\[
 \sum_{(a_j)}
 \left(\bigotimes_j c v_{a_j}^{W_j}\right)
 T\left(\bigotimes_j u_{a_j}^{W_j}\right)
    =\Tr\left(T\left(\bigotimes_j cP_{\one}(W_j)\right)\right).
\]
By \eqref{eq:kirby}, this is an integral linear combination of permitted closed evaluations, also when contracted slots lie in distinct components.

Work over the integer ring $O$ of a finite extension of $\Q_p$, with uniformizer $\varpi$ and fixed integral coordinate modules. We show that invariant multilinear forms are spanned over $O$ by complete contractions. Over the geometric residue field $\kappa$, the central torus forces equal numbers of contravariant and covariant slots for each label. For a general linear factor acting on the reduced space $E$ over $\kappa$, the corresponding invariant space is
\[
 \big((E^*)^{\otimes r}\otimes E^{\otimes r}\big)^{\GL(E)}
 \simeq \End_{\GL(E)}(E^{\otimes r})
 =\operatorname{span}_{\kappa}\{\sigma:\sigma\in S_r\}.
\]
The last equality is Schur--Weyl duality over an infinite field of arbitrary characteristic~\cite[Theorem 1]{Doty}. The permutation operators give precisely the contractions. Applying this to each factor and descending the spanning assertion to the residue field, we can match the reduction of an integral invariant by an integral linear combination of contractions. Subtract the combination and divide by $\varpi$; the result remains invariant by torsion freeness of the coordinate modules and group coordinate ring. If $\mathcal I$ is the finite $O$-module of invariant multilinear forms and $\mathcal D$ the span of the contractions, we have shown
\[
 \mathcal I=\mathcal D+\varpi\mathcal I
 \quad\Longrightarrow\quad \mathcal I/\mathcal D=0
\]
by Nakayama's lemma.

Let $f$ be an integral invariant homogeneous polynomial of degree $d>0$ and $F_l$ the symmetric polarization of $f^l$ in characteristic zero. Put $r=dl$ and let $e_1,\ldots,e_b$ be the coordinate basis of the ambient representation. Comparing coefficients on the diagonal gives, for $|\nu|=r$,
\[
 [X^\nu] f(X)^l
 =\binom{r}{\nu_1,\ldots,\nu_b}
 F_l(\underbrace{e_1,\ldots,e_1}_{\nu_1},\ldots,
     \underbrace{e_b,\ldots,e_b}_{\nu_b}).
\]
Writing $s_p(n)$ for the sum of the base-$p$ digits of $n$, Legendre's formula yields
\[
 v\binom{r}{\nu_1,\ldots,\nu_b}
 =\frac{\sum_j s_p(\nu_j)-s_p(r)}{p-1}
 \le b(1+\lfloor\log_p r\rfloor)=:B_r .
\]
Thus $p^{B_r}F_l$ is integral and invariant. Its evaluation on $x$ is integral by the contraction argument, so
\[
 0\le v\big(p^{B_r}F_l(x,\ldots,x)\big)
   =B_r+l\,v(f(x)),\qquad
 v(f(x))\ge-\frac{B_{dl}}{l}\longrightarrow0 .
\]
Every homogeneous part of an invariant is invariant. Hence every integral invariant polynomial has integral value at $x$.

Let $Z$ be the reduced closure of the generic orbit in the affine space over $O$. It is integral and flat over $O$, and $G$-stable by generic stability and flatness of the group. If $Z_\kappa=\varnothing$, then $\varpi^{-1}\in O[Z]^G$. The equivariant surjection from the ambient coordinate ring onto $O[Z]$ and power reductivity~\cite[Proposition 2.1]{E} give an integral invariant polynomial $f$ satisfying
\[
 f|_Z=\varpi^{-N}\quad(N>0),\qquad v(f(x))=-N v(\varpi)<0.
\]
This contradicts integrality of the invariant evaluations.

Choose a closed point $z$ on the special fiber and a nonzero function $h$ with $Z[1/(\varpi h)]$ contained in the generic orbit, which is open in its closure. In $R_z=\OO_{Z,z}$ complete $\varpi h$ to a system of parameters $\varpi h,t_2,\ldots,t_d$, where $d=\dim R_z$. By the height theorem there is a prime $\mathfrak p$ minimal over $(t_2,\ldots,t_d)$ with $\varpi h\notin\mathfrak p$. Since
\[
 \dim R_z/(\mathfrak p,\varpi h)=0,\qquad
 \varpi h\ne0\text{ in }R_z/\mathfrak p,
\]
the local domain $R_z/\mathfrak p$ has dimension one. The dimension formula \cite[Tag 02IJ]{Stacks}, with the residue field of $z$ finite, shows that its fraction field is finite over $\operatorname{Frac}O$. Normalize and take a branch over $z$. Its generic point lies in $Z[1/(\varpi h)]$, hence in the orbit. A final finite extension supplies a preimage in $G$ under the orbit map.
\end{proof}

Fix a nonprincipal ultrafilter $\fp$ on $\NN$. Form a field $K$ by taking the ring of sequences in $\overline{\Q}_p$ bounded in absolute value modulo the ideal of sequences whose absolute values tend to zero along $\fp$. Write
\[
                  |[(z_l)]|_K=\lim_{\fp}|z_l|_p,\qquad
                  v=-\log_p|\cdot|_K .
\]
One may alter a representative off a set belonging to $\fp$. If $x=[(z_l)]\ne0$, then for some $\epsilon>0$ the set $\{l:|z_l|_p\ge\epsilon\}$ belongs to $\fp$. On this set take $y_l=z_l^{-1}$, and take $y_l=0$ elsewhere. Then
\[
 \sup_l|y_l|_p\le\epsilon^{-1},\qquad x[(y_l)]=1.
\]
For a monic polynomial $P(T)=T^n+\sum_{i<n}a_iT^i$ over $K$, choose bounded representatives $a_{i,l}$ and a root $z_l$ of $P_l(T)=T^n+\sum_{i<n}a_{i,l}T^i$. The non-Archimedean root bound gives
\[
 |z_l|_p\le\max\{1,\max_{i<n}|a_{i,l}|_p\},\qquad P([(z_l)])=[(P_l(z_l))]=0.
\]
Thus $K$ is algebraically closed. The constant sequences embed $\overline{\Q}_p$ isometrically, so $K$ has characteristic zero. For $r\in\RR$ choose rational $r_l\to r$ and $a_l$ with $v(a_l)=r_l$. Then $v([(a_l)])=r$, so the value group is $\RR$. Polynomial identities on fixed finite sets of bounded coordinates pass to $K$.

\begin{lemma}\label{lem:linear}
Assume \eqref{eq:link}. For finitely many fixed trivalent morphisms in $\B$ there is a constant $B$ such that every closed diagram using these morphisms $k$ times in total has evaluation $z$ with $v(z)\ge-Bk$. The number of structural operations is unrestricted.
\end{lemma}
\begin{proof}
We first test all trivalent inclusion and projection bases at once. For simples $i,j,k$ put $V_{ij}^k=\Hom_\B(k,i\otimes j)$. Choose bases $u_a:k\to i\otimes j$ and dual projections $v_a:i\otimes j\to k$ such that $v_a u_b=\delta_{ab}\id_k$. Fix the unit constraints when $i$ or $j$ is the unit. For any finite batch of indexed diagrams we may require integral evaluations when every $u_a$ is unscaled and every $v_a$ is multiplied by $c$. Indeed, bend these slots into states and costates of $i\otimes j\otimes k^*$ using the two pivotal dualities. Writing $\widehat u_a,\widehat v_a$ for the bent maps gives
\[
 \widehat v_a\widehat u_b=\Tr(v_a u_b)=d_k\delta_{ab},
 \qquad \sum_a\widehat u_a(c\widehat v_a)
       =cd_kP_\one(i\otimes j\otimes k^*).
\]
Since $d_k$ is integral, the proof of Lemma~\ref{lem:tests} applies by \eqref{eq:kirby}. Only structural operations are needed in the diagrams left after contraction. Dual labels may be treated formally. For a self-dual simple, an identification with its dual and the inverse can equivalently be used, since its invariant form has transpose equal to itself up to a sign by simplicity and involutivity of transpose. Such signs do not affect integrality.

To bound the basis changes uniformly, fix coherent unit constraints and let $x_0$ consist of the associator and braiding matrices, twists, their inverses, and both evaluations and coevaluations of simples. Each entry can be read by closing a diagram with a bounded number of trivalent vertices. For example, let $u:s\to(ij)k$ and $v:i(jk)\to s$ be composites of two basis inclusions and two dual projections, respectively. For the associator $a_{i,j,k}$ we have
\[
 v\,a_{i,j,k}\,u=F_{v,u}\id_s,
 \qquad F_{v,u}=\frac{\Tr(v\,a_{i,j,k}\,u)}{d_s}.
\]
Include these tests at every step. For the example above, the two projections contribute $c^2$, giving $v(c^2d_sF_{v,u})\ge0$. The other coordinates are obtained by the same type of test with a bounded number of vertices. Thus the fixed nonzero dimensions and bounded powers of $c$ give a uniform lower valuation bound for the coordinates of $x_l$.

Let $G$ be the product of the general linear groups of the unfixed $V_{ij}^k$. Every point in the geometric orbit closure of $x_0$ still gives a rigid category with the same fusion rules. Indeed, the inverse, pentagon, hexagon, unit and snake equations hold throughout the closure. These are polynomial equations since inverses are included. At any such point an infinitesimal stabilizer of the associator is a normalized natural endomorphism $h_{X,Y}$ of the tensor product satisfying, up to the associator,
\[
 h_{X\otimes Y,Z}+h_{X,Y}\otimes\id_Z
       =h_{X,Y\otimes Z}+\id_X\otimes h_{Y,Z}.
\]
This is the degree two cocycle equation for the identity tensor functor. By the vanishing theorem of Etingof--Nikshych--Ostrik~\cite[Theorem 2.27]{ENO} it is a coboundary, acting on $V_{ij}^k$ by $(a_i+a_j-a_k)\id$ with $a_{\one}=0$. These scalars automatically preserve the braiding and twists. Preservation of duality is equivalent to $a_i+a_{i^*}=0$ for all $i$. The parameterization has zero kernel: if the associated coboundary is zero, then
\[
 [i^{\otimes n}:j]>0\quad\Longrightarrow\quad a_j=na_i.
\]
Finiteness of the labels and characteristic zero force $a_i=0$. Thus all stabilizers have the dimension of the same parameter space $\{(a_i):a_\one=0,\ a_i+a_{i^*}=0\}$, by smoothness in characteristic zero. The orbit dimension formula $\dim(Gx)=\dim G-\dim G_x$ gives constant orbit dimension throughout the closure. An orbit in the boundary would have strictly smaller dimension, proving closedness.

Enumerate all finite diagrams in the trivalent bases. At step $l$ include the first $l$ diagrams along with the fixed tests above. The bounded skeletal coordinates give a point $x$ over $K$. All equations of the closed orbit hold at $x$. The orbit remains a single orbit after extension of algebraically closed fields, as is also seen by base change of the surjective orbit map. Thus $x=g x_0$ for some $g\in G(K)$.

Each indexed evaluation is polynomial in the skeletal data, including the specified inverses. If a diagram $\Gamma$ has $k$ basis vertices, of which $s$ are projections, its unscaled value $Z_x(\Gamma)$ satisfies $v(Z_x(\Gamma))\ge-sv(c)$. Choose $B_0\ge0$ so that all entries of $g$ and $g^{-1}$ have valuation at least $-B_0$. Expanding the $k$ vertices in the new bases gives
\[
 v(Z_{x_0}(\Gamma))\ge -s v(c)-kB_0\ge-k\big(v(c)+B_0\big).
\]
The left side is the original valuation because the embedding into $K$ is isometric.

Finally, decompose the legs of each fixed trivalent morphism into simples. Naturality propagates the summand labels along every arc without a vertex. Expanding each vertex in the simple trivalent bases and bending legs when necessary gives, for a closed diagram with $k$ vertices,
\[
 Z(G)=\sum_\sigma a_{\sigma,1}\cdots a_{\sigma,k}\, Z_{x_0}(\Gamma_\sigma).
\]
Here $\sigma$ runs over the summand labels and basis indices, including the colors on components without vertices. There are only finitely many oriented versions of each fixed vertex, so there is a uniform $B_1\ge0$ with $v(a_{\sigma,i})\ge-B_1$. The preceding estimate and the ultrametric inequality now give
\[
 v(Z(G))\ge\min_\sigma\left\{\sum_{i=1}^k v(a_{\sigma,i})
                        +v(Z_{x_0}(\Gamma_\sigma))\right\}
 \ge-k\bigl(v(c)+B_0+B_1\bigr).
\]
\end{proof}

We now allow fixed additional morphisms multiplied by scalars that can vary with $l$. Each scalar has valuation converging to a finite real number. At every step $l$ assume that all closed diagrams in the corresponding list have nonnegative valuation. The scalars at each step lie in a finite extension of $\Q_p$, which may depend on $l$.

Use a finite alphabet containing the simple objects, any further objects needed and their duals. Use formal tensor words with the coherence isomorphisms suppressed. Enumerate the countably many closed test diagrams with all words and indices, evaluating the additional morphisms at step $l$. At that step apply Lemma~\ref{lem:tests} to the first $l$ tests, making any choices on the remaining state spaces. Use the ordinary coordinate $1$ for the empty word.

Give $\Hom(X,Y)$ coordinates by bending to $E_{Y\otimes X^*}$. Write $f_a:X\to Y$ and $g_b:Y\to Z$ for the unbent basis states, and $h_d:X\to Z$ for the unbent output basis, with dual costates $v_d^{ZX^*}$. At step $l$ the composition coefficients satisfy
\[
 \begin{aligned}
 g_b f_a&=\sum_d \mu_{ba}^d h_d, &
 \mu_{ba}^d&=v_d^{ZX^*}\widehat{g_b f_a},\\
 v(c\mu_{ba}^d)&=v\big((c v_d^{ZX^*})\widehat{g_b f_a}\big)\ge0,&
 v(\mu_{ba}^d)&\ge-v(c)
 \end{aligned}
\]
for all sufficiently large $l$, by the integrality of the closed test. If $F$ is any fixed open diagram with output $\widehat F=\sum_d F_d u_d^W$ using basis states and scaled costates, then
\[
 cF_d=(c v_d^W)\widehat F,\qquad v(F_d)\ge-v(c).
\]
This bound applies to tensor products, structural maps and designated morphisms; scalar outputs have nonnegative valuation.

Over the field $K$ constructed above, for each pair of words take $\Hom_{\mathscr B}(X,Y)=K^{\dim\Hom_\B(X,Y)}$. The operation matrices are classes of their bounded coordinate sequences. The ribbon identities and relations of designated morphisms with bounded scalar coefficients are polynomial identities in finitely many coordinates and pass to $K$. This defines the ribbon category $\mathscr B$. For a closed diagram $\Gamma$ its evaluation is $Z_{\mathscr B}(\Gamma)=[(Z_l(\Gamma))]$.

Let $\OO$ be the valuation ring of $K$. In each morphism space let $L_0$ be the coordinate lattice and $L$ the $\OO$-span of the open diagrams just described. Unbending the basis states gives $L_0\subseteq L$. Conversely, bend $f\in L(X,Y)$ to a state $\widehat f=\sum_a f_a u_a^W$ with $W=YX^*$. Testing each coordinate gives
\[
 (c v_a^W)\widehat f=c f_a\in\OO
 \quad\Longrightarrow\quad f_a\in c^{-1}\OO .
\]
Thus
\begin{equation}\label{eq:lattices}
L_0\subseteq L\subseteq c^{-1} L_0,\qquad L(\one,\one)=\OO .
\end{equation}
Closure of the open diagrams under gluing and juxtaposition gives
\[
 L(Y,Z)\circ L(X,Y)\subseteq L(X,Z),\qquad
 L(X,Y)\otimes L(U,V)\longrightarrow L(XU,YV).
\]
Put $C_0=v(c)$ and set
\[
 w_0(f)=\sup\{v(a):a\in K^\times,\ f\in a L\},\qquad w_0(0)=+\infty .
\]
The function $w_0$ satisfies the non-Archimedean inequality
\[
 w_0(f+g)\ge\min(w_0(f),w_0(g)),
\]
together with the scalar and product rules
\[
 \begin{aligned}
 w_0(af)&=v(a)+w_0(f),\\
 w_0(gf)&\ge w_0(g)+w_0(f),\\
 w_0(f\otimes g)&\ge w_0(f)+w_0(g).
 \end{aligned}
\]
Indeed, $f\in aL$ and $g\in bL$ imply $gf\in abL$ and $f\otimes g\in abL$. Values below either supremum can be used as scaling values since $L$ is stable under $\OO$. On scalars $w_0=v$. For minimum coordinate valuation $\vmin$, equation~\eqref{eq:lattices} gives
\[
 \begin{aligned}
 f\in aL_0&\Longleftrightarrow \vmin(f)\ge v(a),\\
 f\in aL&\Longrightarrow f\in ac^{-1}L_0
             \Longrightarrow \vmin(f)\ge v(a)-C_0,\\
 &\hspace{10mm}\vmin(f)\le w_0(f)\le \vmin(f)+C_0.
 \end{aligned}
\]
Bending and unbending are isometries, since each is inverse to the other and both use structural morphisms in $L$.
For $f\ne0$, choose $a$ with $v(f_a)=\vmin(f)$. The corresponding test satisfies
\[
 v\big((c v_a^W)\widehat f\big)=C_0+\vmin(f)\le C_0+w_0(f).
\]
Separate tests on tensor factors can be performed on their tensor product using structural crossings. For $f:X\to Y$ and $g:U\to V$, naturality gives
\[
 \begin{aligned}
 \widehat f\otimes\widehat g
 &= (\id_Y\otimes c_{X^*,V}^{-1}\otimes\id_{U^*})
   (f\otimes g\otimes\id_{X^*U^*})\\
 &\qquad\circ(\id_X\otimes c_{X^*,U}\otimes\id_{U^*})
   (\coev_X\otimes\coev_U).
 \end{aligned}
\]
For nonzero $f,g$, choose coordinate tests $s_f,s_g$ as above. The scalar
\[
 (s_f\otimes s_g)(\widehat f\otimes\widehat g)
 =(s_f\widehat f)(s_g\widehat g)\ne0
\]
is a test of $f\otimes g$ using only structural maps and costates in $L$, with valuation at most $w_0(f)+w_0(g)+2C_0$. Therefore tensors of nonzero morphisms are nonzero and
\begin{align}
 w_0(f\otimes g)&\le w_0(f)+w_0(g)+2C_0,\label{eq:double}\\
 n w_0(f)&\le w_0(f^{\otimes n})\le n(w_0(f)+C_0).\label{eq:nfold}
\end{align}

\begin{proposition}\label{prop:norm}
There are non-Archimedean valuation functions $w$ on these morphism spaces such that
\begin{align}
 w(gf)&\ge w(g)+w(f),\qquad
 w(f\otimes g)=w(f)+w(g),\qquad w(\id_\one)=0,\label{eq:metric}\\
 n w(f)-C_0&\le w_0(f^{\otimes n})\le n w(f)\qquad (n\ge1).\label{eq:defect}
\end{align}
The structural and designated morphisms have nonnegative value. In addition, for every word $Y$ and every $s:Y\to\one$ of value zero, there exists $z:\one\to Y$ with
\begin{equation}\label{eq:test}
                      w(z)\ge0,\qquad v(sz)\le C_0.
\end{equation}
\end{proposition}
\begin{proof}
For $f\ne0$ write $a_n=w_0(f^{\otimes n})$. Define $w(f)=\sup_{n\ge1}a_n/n$ and put $w(0)=+\infty$. By \eqref{eq:nfold} the supremum is finite. Comparing any two lengths $m,n$ at their common multiple gives
\[
                  n a_m\le a_{mn}\le m(a_n+C_0).
\]
Divide by $mn$ and take the supremum over $m$ to get
\[
 \frac{a_n}{n}\le w(f)\le\frac{a_n+C_0}{n}.
\]
This proves \eqref{eq:defect} and $a_n/n\to w(f)$. Hence,
\[
 w(f^{\otimes k})=\lim_{n\to\infty}\frac{a_{kn}}{n}=k w(f),
 \qquad w_0(f)\le w(f)\le w_0(f)+C_0.
\]

For a nonzero $h$ write $a_n(h)=w_0(h^{\otimes n})$. Both braidings and their inverses have nonnegative $w_0$, so naturality lets us regroup $(f\otimes g)^{\otimes n}$ into $f^{\otimes n}\otimes g^{\otimes n}$ without changing its value. For nonzero $f,g$, superadditivity and \eqref{eq:double} give
\[
 0\le a_n(f\otimes g)-a_n(f)-a_n(g)\le2C_0 .
\]
Dividing by $n$ gives $w(f\otimes g)=w(f)+w(g)$ in the limit. For composable maps and nonzero scalars, we likewise have
\[
 \begin{aligned}
 w(gf)&=\lim_{n\to\infty}\frac{w_0(g^{\otimes n}f^{\otimes n})}{n}
                \ge w(g)+w(f),\\
 w(af)&=\lim_{n\to\infty}\frac{nv(a)+w_0(f^{\otimes n})}{n}
                =v(a)+w(f).
 \end{aligned}
\]

For the ultrametric inequality take nonzero parallel maps $f,g$ and expand
\[
 (f+g)^{\otimes n}=\sum_{I\subseteq\{1,\ldots,n\}}H_I,
 \qquad H_I=\bigotimes_{j=1}^n h_j,\quad
 h_j=\begin{cases}f&j\in I,\\g&j\notin I.\end{cases}
\]
Regroup a term $H=H_I$ with $i=|I|$ copies of $f$ and apply \eqref{eq:defect} to the two blocks, with the empty block contributing zero to the valuation.
\[
 \begin{aligned}
 w_0(H)&\ge i w(f)+(n-i)w(g)-2C_0\\
 &\ge n\min\{w(f),w(g)\}-2C_0 .
 \end{aligned}
\]
The ultrametric inequality for $w_0$ gives the same lower bound for the sum. Dividing by $n$ and passing to the limit gives the ultrametric inequality for $w$.

Finally for $s:Y\to\one$ the coordinate test above, unbent to a state $z:\one\to Y$, gives $w(z)\ge0$ and $v(sz)\le w_0(s)+C_0\le C_0$ if $w(s)=0$.
\end{proof}

The field $K$ is spherically complete. A chain of closed balls has a countable cofinal subchain by the real value group, since nested balls of the same radius coincide. For the conditions $v(x-a_j)\ge r_j$ choose representatives $a_{j,l}$ for the centers. It suffices to satisfy each of the countably many conditions
\[
             v(x_l-a_{j,l})\ \ge\ r_j-1/m,\qquad j,m\ge1,
\]
on a set of indices belonging to $\fp$. Every finite sublist is so satisfiable using the representative of the center of a sufficiently small ball. Enumerate the conditions and at index $l$ choose a solution of the longest solvable initial segment of length $k_l\le l$. Then
\[
 \{l:k_l\ge n\}\in\fp\quad(n\ge1).
\]
The first condition bounds the absolute values of the solutions on a set in $\fp$. After modifying the sequence elsewhere, it defines an element $x\in K$ satisfying $v(x-a_j)\ge r_j-1/m$ for every $j,m$, hence $v(x-a_j)\ge r_j$ for every $j$.

Every finite-dimensional space with such a valuation has an orthogonal basis over $K$. Inductively, the span $U=\sum_{i=1}^r K e_i$ of an orthogonal family satisfies
\[
 w\left(\sum_i a_i e_i\right)=\min_i\{v(a_i)+w(e_i)\},
\]
and is spherically complete, being a finite maximum-norm sum of copies of $K$ with weights. For $x\notin U$, intersect the nested balls of approximants to obtain a closest point $u_0\in U$. Put $z=x-u_0$; then $w(z)=\sup_{u\in U}w(x-u)$. The ultrametric inequality and maximality give
\[
 w(z+u)\ge\min\{w(z),w(u)\},\qquad w(z+u)\le w(z).
\]
For unequal values there is ultrametric equality, and for equal values the second inequality gives equality as well. Thus $w(z+u)=\min\{w(z),w(u)\}$, enlarging the orthogonal family. The value group permits each basis vector to be scaled to value zero.

Let $\T_0$ have the same words and the morphisms of value at least zero, and let $\T$ be its quotient by those of strictly positive value:
\[
 \Hom_{\T_0}(X,Y)=\{f:w(f)\ge0\},\qquad
 \Hom_\T(X,Y)=\frac{\{f:w(f)\ge0\}}{\{f:w(f)>0\}}.
\]
These are monoidal categories over $\OO$ and the residue field, respectively, by \eqref{eq:metric}. Braiding and rigidity descend because all their structural maps have nonnegative value. If $(e_i)_{i=1}^r$ is an orthogonal basis of value zero, then
\[
 \Hom_{\T_0}(X,Y)=\bigoplus_{i=1}^r\OO e_i,
 \qquad \Hom_\T(X,Y)=\bigoplus_{i=1}^r(\OO/\mathfrak m)\bar e_i.
\]
In particular
\begin{equation}\label{eq:preserve}
 \dim_{\OO/\mathfrak m}\Hom_{\T}(X,Y)=\dim_K\Hom_{\mathscr B}(X,Y)
                                  =\dim\Hom_{\B}(X,Y).
\end{equation}

\section{Integrality of ribbon graph evaluations}\label{sec:graphs}
Work with the valuation of Proposition~\ref{prop:norm} and the dimension identity \eqref{eq:preserve}, in arbitrary residue characteristic.

Suppose $A$ in $\mathscr B$ is a braided commutative associative algebra with product $m$, unit $\eta$ and $\Hom(\one,A)=K\eta$. Let $e:A\to\one$ have $e\eta=1$ and suppose $b=e m$ is a nondegenerate pairing with copairing $C$. Assume $\eta,e,b,C$ have nonnegative value. Put $a=\FP_\B(A)$ in the original category, which is a real number at least one. For each original simple $R$ put $f_R=\FP_\B(R)$. Rigidity and the preservation of dimensions in \eqref{eq:preserve} give, for $j\ge0$,
\begin{align}
  \sum_R f_R \dim\Hom_\T(R A^{\otimes j},\one)&=a^j, \notag\\
  \sum_R f_R \dim\Hom_\T(R A^{\otimes j},A)&=a^{j+1}. \label{eq:dim}
\end{align}
Indeed, for $V=\one$ or $A$, equation~\eqref{eq:preserve} and rigidity give
\[
 \dim\Hom_\T(R A^{\otimes j},V)
 =\dim\Hom_\B(R,V(A^{\otimes j})^*)
 =[V(A^{\otimes j})^*:R].
\]
The weighted sum is $\FP_\B(V)a^j$ in $\RR$.

Suppose $M=\alpha m$ has nonnegative value with $v(\alpha)=t>0$. Write $M^{[j]}=\alpha^{j-1}m^{[j]}$ for the $j$-fold product, with $M^{[1]}=\id_A$.
\begin{theorem}\label{thm:decay}
Under these assumptions, $w(M^{[r]})>0$ for some $r\ge2$.
\end{theorem}
Suppose, to the contrary, that $w(M^{[j]})=0$ for every $j\ge1$. The identity has value zero since it is nonzero, has nonnegative value and is idempotent.

In the additive envelope of $\T_0$, adjoin a unit to $(A,M)$ by taking $B=\one\oplus A$ with multiplication given in block notation by
\[
   \mu_B\big((a,x),(a',x')\big)=(aa',ax'+a'x+M(x,x')) .
\]
Associativity and braided commutativity of $M$ give
\[
 \mu_B(\mu_B\otimes\id_B)=\mu_B(\id_B\otimes\mu_B),
 \qquad \mu_B c_{B,B}=\mu_B.
\]
The augmentation $\pi:B\to\one$ is the first projection. The original unit $\eta$ and the augmentation satisfy
\[
 \pi\mu_B=\pi\otimes\pi,\qquad M(\eta\otimes\id_A)=\alpha\id_A.
\]

For a word $Y$ let $E_0(Y)=\Hom_{\T_0}(Y,B)$ consist of pairs $h=(f,u)$ with $f:Y\to\one$ and $u:Y\to A$. Write $w_\oplus(h)=\min(w(f),w(u))$. Define
\[
 h\star k=\mu_B(h\otimes k),\qquad q=(0,\id_A)\in E_0(A).
\]
For $h$ on $Y$ and $k$ on $Z$, this product is a form on $YZ$. It is associative, is superadditive for $w_\oplus$, and satisfies
\begin{equation}\label{eq:prod}
 (k\star h)c_{Y,Z}=h\star k,\qquad
 qM=q\star q,\qquad q^{\star j}=(0,M^{[j]}).
\end{equation}
The first identity uses naturality and $\mu_B c_{B,B}=\mu_B$. Reduce modulo strictly positive value to $E_1(Y)=\Hom_{\T}(Y,B)$, with bars for reduced forms. Define
\[
 I(Y)=\{\bar h\in E_1(Y):\ \bar q^{\star s}\star\bar h=0
                  \ \text{for some }s\ge1\},\qquad E(Y)=E_1(Y)/I(Y).
\]
For fixed $Y$, define $L_s:E_1(Y)\to E_1(A^{\otimes s}Y)$ by $L_s(\bar h)=\bar q^{\star s}\star\bar h$. Associativity gives
\[
 \ker L_s\subseteq\ker L_{s+1},\qquad I(Y)=\bigcup_{s\ge1}\ker L_s.
\]
Thus $I(Y)$ is a subspace. For $u:Y'\to Y$, one has $L_s(\bar h u)=(L_s\bar h)(\id_{A^{\otimes s}}\otimes u)$, so precomposition descends. Multiplication on the left by $\bar q$ also preserves the subspaces.

\begin{lemma}\label{lem:descend}
The projection to the first summand vanishes on $I(Y)$ for every $Y$.
\end{lemma}
\begin{proof}
Suppose $\bar h\in I(Y)$ has a lift $h=(f,u)$ with $w(f)=0$. For some $s\ge1$ and $\delta>0$ we have $w_\oplus(q^{\star s}\star h)\ge\delta$. Take $l$ copies of this product. All the $q$'s can be moved to the left by \eqref{eq:prod} with no loss, as structural crossings and their inverses have nonnegative value. With $j=sl$ this gives
\begin{equation}\label{eq:cost}
       w_\oplus(q^{\star j}\star h^{\star l})\ge l\delta .
\end{equation}
Bending $M^{[j]}$ by $b$ gives $b(M^{[j]}\otimes\id_A)=\alpha^{j-1} e m^{[j+1]}$ of value zero. The inverse bend uses $C$. By \eqref{eq:test} there is $z:\one\to A^{\otimes(j+1)}$ of nonnegative value with $v(\alpha^{j-1}e m^{[j+1]}z)\le C_0$. As $\Hom_{\mathscr B}(\one,A)=K\eta$ and $e\eta=1$,
\begin{equation}\label{eq:gamma}
       q^{\star(j+1)}z=(0,\alpha^j m^{[j+1]}z)=(0,\gamma\eta),
                     \qquad v(\gamma)\le t+C_0 .
\end{equation}
Multiplying the expression in \eqref{eq:cost} on the left by $q$ and precomposing with $z$ gives
\[
 w_\oplus\big((q^{\star(j+1)}\star h^{\star l})
                  (z\otimes\id_{Y^{\otimes l}})\big)\ge l\delta .
\]
Write $h^{\star l}=(f^{\otimes l},u_l)$ with $w(u_l)\ge0$. By \eqref{eq:gamma}, the form in this estimate is
\[
 (0,\gamma\eta)\star (f^{\otimes l},u_l)
                =\big(0,\gamma(\eta f^{\otimes l}+\alpha u_l)\big).
\]
Apply $e$ to the second component. Exact tensor additivity gives $w(f^{\otimes l})=0$, whereas $w(\alpha e u_l)\ge t>0$. Since these values differ, the ultrametric inequality is an equality. Together with \eqref{eq:gamma} this gives
\[
 \begin{aligned}
 l\delta
 &\le w\big(\gamma(f^{\otimes l}+\alpha e u_l)\big)\\
 &=v(\gamma)+\min\{0,w(\alpha e u_l)\}
 =v(\gamma)\le t+C_0 .
 \end{aligned}
\]
Choosing $l>(t+C_0)/\delta$ yields a contradiction.
\end{proof}

Consequently the first summand embeds in $E(Y)$. In fact the projection $P$ onto it is well defined by
\[
 P[(\bar f,\bar u)]=[(\bar f,0)],\qquad
 P^2=P,\qquad \operatorname{im}P\simeq\Hom_\T(Y,\one).
\]
We now write $M,q$ for their reductions.

For a prefix $X$ and suffix $Y$ use the following linear map,
\begin{equation}\label{eq:insert}
 J_{X,Y}:E(XY)\longrightarrow E(XAY),\qquad
          J_{X,Y}h=(q\star h)(c_{X,A}\otimes\id_Y).
\end{equation}
The map descends by stability of $I$. For a representative $h$ before quotienting, associativity gives
\[
 q^{\star s}\star J_{X,Y}h
 =(q^{\star(s+1)}\star h)
   (\id_{A^{\otimes s}}\otimes c_{X,A}\otimes\id_Y).
\]
Since the last factor is invertible, $J_{X,Y}h\in I(XAY)$ implies $h\in I(XY)$, proving injectivity on the quotient. The first component of $q$ is zero, so $PJ_{X,Y}=0$. Moreover $P(hu)=(Ph)u$ for every precomposition by a morphism $u$ in $\T$.

Insertion is natural under precomposition on the prefix and suffix. For two insertions into $X|Y|Z$, the two orders on $XAYAZ$ are related by a crossing of the separated $A$-strands. Put
\[
 F=(\id_A\otimes c_{XY,A}\otimes\id_Z)
                      (c_{X,A}\otimes\id_{YAZ}),
\]
one has
\[
 (\id_A\otimes c_{X,A}\otimes\id_{YZ})
                  (c_{XAY,A}\otimes\id_Z)
           =(c_{A,A}\otimes\id_{XYZ})F.
\]
The identity follows from naturality of $c_{-,A}$ with respect to $c_{X,A}\otimes\id_Y$ and the hexagon for $c_{AXY,A}$. Since $(q\star q)c_{A,A}=q\star q$, both orders give the same form, as shown below with the suffix $Z$ omitted.
\begin{center}\resizebox{\linewidth}{!}{\insdiagram}\end{center}
For $Y=\one$ the other hexagon identifies consecutive insertions with insertion of $q\star q$; the same calculation applies at a shared gap between marked factors.

Mark some $A$-factors in a word. Each of the following operations replaces the marked factor by two factors, retaining the mark on the first child. At mark $i$ let $Q_i$ insert $q$ immediately before the mark, let $R_i$ insert $q$ immediately after it, and let $M_i$ precompose by $M$ at that factor. Write $D_i=Q_i-R_i$. After one such operation let $B_i$ insert $q$ just after the two children. In each composite the rightmost operator acts first. Operations at distinct marks commute by the preceding calculation, naturality and the tensor interchange law. At one mark, dropping the index, we have
\begin{equation}\label{eq:local}
 Q^2=RQ,\quad MQ=Q^2,\quad MR=BM,\quad QR=BQ,\quad
                         PM=MP,\quad PQ=0 .
\end{equation}
The first equality uses consecutive insertion, the second uses $qM=q\star q$, the third uses naturality, and the fourth exchanges two insertions. In particular
\begin{equation}\label{eq:difference}
 DQ=0,\qquad B(M-Q)=(Q-M)D,\qquad
                        Dg=0\ \Longrightarrow\ Mg=Qg.
\end{equation}
Indeed, $DQ=Q^2-RQ=0$. Expanding the second identity using \eqref{eq:local} gives
\[
 (Q-M)D=Q^2-MQ-QR+MR=Q^2-Q^2-BQ+BM=B(M-Q).
\]
If $Dg=0$, then $B(M-Q)g=0$. Injectivity of the insertion $B$ gives $Mg=Qg$.

\begin{lemma}\label{lem:slots}
If $Pt=t$ and $\prod_{i\in S}D_i\,t=0$ for a finite set $S$ of marked positions, then $t=0$.
\end{lemma}
\begin{proof}
Induct on $|S|$, with the empty product equal to the identity. By \eqref{eq:difference}, we can replace $D_i$ by $M_i-Q_i$ in the vanishing relation while keeping the operators at other marks fixed. Repeat at every mark. Since $PM_i=M_iP$, $PQ_i=0$ and $Pt=t$, applying $P$ gives
\begin{equation}\label{eq:kill}
0=P\prod_{i\in S}(M_i-Q_i)t
   =\left(\prod_{i\in S}M_i\right)Pt=\left(\prod_{i\in S}M_i\right)t .
\end{equation}
Suppose $t\ne0$. Fix $i\in S$ and put $g=\prod_{j\ne i}D_j\,t$, with $j$ ranging over $S$. Since $D_i g=0$, equation~\eqref{eq:difference} gives $M_i g=Q_i g$. Hence
\[
 P M_i t=M_i t,\qquad
 \prod_{j\in S}D_j\,(M_i t)=D_iM_i g=D_iQ_i g=0 .
\]
If $M_i t=0$, commutation at distinct marks and injectivity of $Q_i$ give
\[
 0=\Big(\prod_{j\ne i}D_j\Big)M_i t=M_i g=Q_i g
 \quad\Longrightarrow\quad g=0.
\]
The induction hypothesis for $S\setminus\{i\}$ would then give $t=0$. Thus $M_i t\ne0$ and satisfies both original hypotheses, with the mark retained on the first child. Applying this argument once at every mark contradicts \eqref{eq:kill}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:decay}]
On $RA^{\otimes n}$ let $J_i$ insert $q$ at the $i$-th position among the $A$'s. The map
\[
 \bigoplus_{i=1}^n\Hom_\T(R A^{\otimes(n-1)},\one)
       \longrightarrow E(R A^{\otimes n}),\qquad
       (t_i)_i\longmapsto\sum_i J_i t_i
\]
is injective. Suppose the sum vanishes and fix $i$. For $j\ne i$, denote the corresponding mark before insertion by $j'=j$ if $j<i$ and $j'=j-1$ if $j>i$. Consecutive insertion gives $D_j J_j=0$. Commuting the remaining operations past the insertion at $i$ gives
\[
 0=\Big(\prod_{j\ne i}D_j\Big)\sum_k J_k t_k
   =\Big(\prod_{j\ne i}D_j\Big)J_i t_i
   =\widetilde J_i\Big(\prod_{j\ne i}D_{j'}\Big)t_i .
\]
Here $\widetilde J_i$ inserts at the corresponding gap after the other marks have split. It is injective by \eqref{eq:insert}. Since $Pt_i=t_i$, Lemma~\ref{lem:slots} now gives $t_i=0$ for every $i$.
Each $J_i$ has image in the image of the second summand $\Hom_\T(R A^{\otimes n},A)$, since the first component of $q$ is zero. Thus, for each simple letter $R$,
\[
 n\dim\Hom_\T(R A^{\otimes(n-1)},\one)\le\dim\Hom_\T(R A^{\otimes n},A).
\]
Multiplying by $f_R$ and summing over $R$, equation~\eqref{eq:dim} gives
\[
 \begin{aligned}
 n a^{n-1}
 &=\sum_R f_R n\dim\Hom_\T(RA^{\otimes(n-1)},\one)\\
 &\le\sum_R f_R\dim\Hom_\T(RA^{\otimes n},A)
 =a^{n+1}.
 \end{aligned}
\]
Thus $n\le a^2$ for every $n\ge1$, a contradiction.
\end{proof}

We now pass from the strict growth theorem to closed graph evaluations. Fix the algebra $A$ of Theorem~\ref{thm:graph} and an arbitrary finite place of its field of definition. The framed-link integrality condition \eqref{eq:link} holds by Proposition~\ref{prop:links}.
\begin{proof}[Proof of Theorem~\ref{thm:graph}]
Use $b,C$ to make $A$ a self-dual label by transporting the duality through the isomorphism $A\to A^*$ induced by $b$. In these conventions the two snake identities read
\[
 (b\otimes\id_A)(\id_A\otimes C)=\id_A,
 \qquad (\id_A\otimes b)(C\otimes\id_A)=\id_A.
\]
Pivotal symmetry makes the convention compatible with both turns. An unmarked closed component can therefore be evaluated by the ordinary ribbon calculus. Associativity gives
\[
 b(m\otimes\id_A)=e m(m\otimes\id_A)
 =e m(\id_A\otimes m)=b(\id_A\otimes m)=e m^{[3]}.
\]
Together with pivotal symmetry this makes the trivalent form invariant under cyclic rotation, so any leg can be taken as output in cyclic order. The oriented versions use the induced identification of $A$ with its dual. All crossings are structural.

The endpoint and unit identities are
\[
 \begin{gathered}
 b(\eta\otimes\id_A)=e=b(\id_A\otimes\eta),\qquad e\eta=1,\\
 m(\eta\otimes\id_A)=\id_A=m(\id_A\otimes\eta).
 \end{gathered}
\]
Slide each unit along its strand by naturality with the braiding, then use these identities at the next vertex or at a second unit endpoint. A component without vertices is treated by \eqref{eq:link}, decomposing its color into simples. Hence it suffices to consider closed trivalent graphs without unit endpoints, possibly linked with ordinary closed strands.

Write $Z(G)$ for the evaluation and $k(G)$ for the number of trivalent vertices, counting $m$ once and $b,C$ as bends. Take
\begin{equation}\label{eq:rate}
 t_*=\max\left\{0,\ \sup_{k(G)>0,\, Z(G)\ne0}
                 \frac{-v(Z(G))}{k(G)}\right\}
\end{equation}
over these graphs, setting $t_*=0$ for an empty family. Lemma~\ref{lem:linear} gives $t_*<\infty$. Suppose $t_*>0$. Choose rational $t_l>t_*$ tending to $t_*$ and scalars $\alpha_l\in\overline{\Q}_p$ with $v(\alpha_l)=t_l$. Use $\alpha_l m$ as the designated multiplication and leave $\eta,e,b,C$ unscaled. For a closed diagram with $k$ scaled vertices, factor out $\alpha_l^k$ and remove unit endpoints. If $G'$ remains with $k'\le k$ vertices, its contribution satisfies
\[
 v\big(\alpha_l^k Z(G')\big)
 \ge kt_l-k't_*\ge k(t_l-t_*)\ge0 .
\]
Here we used \eqref{eq:rate} when $k'>0$ and \eqref{eq:link} when $k'=0$. Thus every designated closed diagram is integral at step $l$.

The construction of Section~\ref{sec:tests} gives a category over $K$ and a valuation $w$. Put $\alpha=[(\alpha_l)]$ and let $M$ be the designated product, so that
\[
 v(\alpha)=t_*,\qquad m=\alpha^{-1}M,\qquad w(M)\ge0.
\]
The relations with bounded coefficients pass to $K$; in particular
\[
 eM=\alpha b,\qquad M(\eta\otimes\id_A)=\alpha\id_A,
 \qquad M(M\otimes\id_A)=M(\id_A\otimes M).
\]
Each designated closed diagram with $k$ scaled vertices has scalar value $\alpha^k Z(G)$.

By \eqref{eq:preserve} and $e\eta=1$, we have $\Hom_{\mathscr B}(\one,A)=K\eta$. With all simple labels in the alphabet, Theorem~\ref{thm:decay} gives $r\ge2$ and $\delta>0$ with $w(M^{[r]})\ge\delta$. Put $b_0=r-1$. For $j\ge b_0$, associativity and \eqref{eq:metric} give
\[
 \begin{aligned}
 M^{[j+1]}&=M^{[r]}\big(M^{[j-b_0+1]}\otimes\id_{A^{\otimes b_0}}\big),\\
 w(M^{[j+1]})&\ge\delta+w(M^{[j-b_0+1]}).
 \end{aligned}
\]
Write $j=u b_0+v_0$ with $0\le v_0<b_0$. Iterating $u$ times and using $w(M^{[v_0+1]})\ge0$ yields
\begin{equation}\label{eq:chunk}
          w(M^{[j+1]})\ \ge\ \delta\left\lfloor j/b_0\right\rfloor .
\end{equation}
Connectivity here refers to the trivalent graph, ignoring crossings and all other colored links. For a component with $j$ vertices take a spanning tree $\tau$. Its thin regular neighborhood is a ball meeting the rest of the diagram in short outgoing arcs. The numbers of internal edges and external legs are
\[
 |E(\tau)|=j-1,\qquad \ell(\tau)=3j-2|E(\tau)|=j+2.
\]
Choose one external leg as the output. A ribbon thickening of the tree is a disk, so rearrangements of its legs can be left to the exterior tangle. After canceling the internal bends by the snake identities, the tree has $j+1$ inputs and one output. Reading terminal vertices as $M$ toward the root and using associativity in the form
\[
 M(M^{[u]}\otimes M^{[v]})=M^{[u+v]},\qquad u,v\ge1,
\]
then identifies the tree coupon with a bend of $M^{[j+1]}$ in the planar ordering of the $j+1$ input legs. Cyclic symmetry permits the required choices of output, and framing on $A$ acts trivially.

The neighborhoods of distinct components can be chosen disjointly. Denote the tree coupons by $F_i$ and the exterior structural diagram, after bending, by $H$. If their vertex counts are $j_i$, the preceding description gives
\[
 w(\widehat F_i)=w(M^{[j_i+1]}),\qquad
 \alpha^{\sum_i j_i}Z(G)=H\Big(\bigotimes_i\widehat F_i\Big).
\]
Equations~\eqref{eq:metric} and \eqref{eq:chunk} give
\[
 \begin{aligned}
 v\bigl(\alpha^{\sum_i j_i} Z(G)\bigr)
 &\ge w(H)+\sum_i w(\widehat F_i)\\
 &\ge\sum_i w(M^{[j_i+1]})
 \ge\delta\sum_i\left\lfloor\frac{j_i}{b_0}\right\rfloor.
 \end{aligned}
\]
Here the exterior tangle has nonnegative value because it is structural.

Fix a diagram $G$ with $s$ components carrying vertices, with respective vertex counts $j_i$ and $k=\sum_i j_i>0$. For the $i$-th connected component $G_i$, trivalence gives
\[
 |E(G_i)|=\frac{3j_i}{2},\qquad
 |E(G_i)|-|V(G_i)|+1=\frac{j_i}{2}+1>0.
\]
It therefore contains a cycle and has a non-bridge edge. Cut a short arc on one such edge in each component. A single ball can be chosen to meet the whole diagram in exactly these arcs as a trivial system of arcs. First take disjoint small balls, one around each arc. Join the balls by thin tubes in the complement of the graph along a tree, avoiding the disjoint disks witnessing boundary parallelism of the arcs. This gives a ball, with the same disjoint disks. Identify the trivial arcs with standard trace-closing arcs, using the self-duality and trivial twist of $A$. The complementary ball in the three-sphere therefore gives an endomorphism $T$ whose trace is $\alpha^k Z(G)$.

Closing $h$ copies in succession keeps the $i$-th cut component connected within each copy, by the non-bridge choice. The cut endpoints concatenate the $h$ copies in a cycle, giving a single component with $h j_i$ vertices. For a two-vertex component the operation is illustrated below.
\begin{center}\resizebox{.97\linewidth}{!}{\cutpicture}\end{center}
Write $T:V\to V$ and let $G^{(h)}$ denote the unscaled graph obtained by closing the $h$ concatenated copies. The cut construction gives
\[
 \Tr(T^h)=\alpha^{hk} Z(G^{(h)}),\qquad
 k(G^{(h)})=hk,\qquad |V(G_i^{(h)})|=hj_i.
\]
The number of components carrying vertices stays equal to $s$. Thus the total loss from rounding down is bounded independently of $h$,
\[
 0\le \frac{hk}{b_0}-\sum_{\nu=1}^s
 \left\lfloor\frac{h j_\nu}{b_0}\right\rfloor
 =\sum_{\nu=1}^s\left(\frac{h j_\nu}{b_0}
    -\left\lfloor\frac{h j_\nu}{b_0}\right\rfloor\right)<s .
\]
For each original simple $Q$, add the $Q^*$ strand and the $i$-colored loop from \eqref{eq:block} at the final seam, with $Y=VQ^*$. They leave the trivalent skeleton unchanged. The tree estimate therefore gives, for every simple $i$ and $h\ge1$,
\begin{equation}\label{eq:strict}
 v\big(\Tr(L_i(Y)(T^h\otimes\id_{Q^*}))\big)\ge\delta\sum_{\nu=1}^s
       \left\lfloor h j_\nu/b_0\right\rfloor
               \ge h\delta k/b_0-s\delta .
\end{equation}
In the original semisimple category over $K$, let $T_{\rm old}$ be the unscaled open diagram and put $S=\alpha^k T_{\rm old}$. For each fixed $i,Q,h$, the construction of Section~\ref{sec:tests} identifies the scalar inside the valuation in \eqref{eq:strict} with
\[
 \Tr\big(L_i(Y)(S^h\otimes\id_{Q^*})\big)
 =\alpha^{kh}\Tr\big(L_i(Y)(T_{\rm old}^h\otimes\id_{Q^*})\big).
\]
Let $\lambda_{Q,u}$ be the eigenvalues of $S_{[Q]}$, counted with algebraic multiplicity. By \eqref{eq:strict}, Lemma~\ref{lem:block} applied to $S$ with $\rho=\delta k/b_0$ gives
\[
 v(\lambda_{Q,u})\ge\frac{\delta k}{b_0}\qquad\text{for all }Q,u .
\]
Decomposing the categorical trace into ordinary traces gives
\[
 \alpha^k Z(G)=\Tr(S)=\sum_Q d_Q\operatorname{tr}(S_{[Q]})
                      =\sum_Q d_Q\sum_u\lambda_{Q,u}.
\]
Since $v(d_Q)\ge0$ and $v(\alpha)=t_*$, we conclude that
\[
 kt_*+v(Z(G))\ge\frac{\delta k}{b_0}
 \quad\Longrightarrow\quad
 \frac{-v(Z(G))}{k}\le t_*-\frac{\delta}{b_0}.
\]
The constants $b_0,\delta$ are independent of $G$. Taking the supremum contradicts \eqref{eq:rate} under the assumption $t_*>0$. Thus $t_*=0$, and removing unit endpoints gives nonnegative valuation for every diagram. Since the finite place was arbitrary, every such evaluation is an algebraic integer.
\end{proof}

\section{Frobenius divisibility via the Drinfeld center}\label{sec:application}
We apply Theorem~\ref{thm:graph} to the canonical algebra of the Drinfeld center of a spherical fusion category. The trace formula below extracts the dimension ratios from ordinary multiplicity spaces, rather than from categorical traces, where cancellation may occur.

Take $\B=Z(\C)$ with its induced ribbon structure. It is modular, $c=D^2$, and $F:\B\to\C$ preserves pivotal traces \cite[Theorem 10.3]{TV}. Let $I$ be the right adjoint of $F$ and $A=I(\one)$. The unit and multiplication of this algebra in $\B$ will be denoted by $\eta,m$. The adjunction counit at $\one$ is a map $\ell:FA\to\one$ in $\C$.
The end description of the central comonad \cite[equations (3.5)--(3.12), Example 4.4]{Shi} gives
\begin{equation}\label{eq:central}
\begin{gathered}
   FI(V)=\bigoplus_{Y\in\Irr\C}YVY^*,\qquad
   FA=\bigoplus_Y A_Y,\\
   A_Y=YY^*,\qquad \ell=\pi_\one,\qquad
   \dim\Hom_{\B}(\one,A)=1.
\end{gathered}
\end{equation}
Here $\pi_Y$ projects onto $A_Y$. With $\sigma_{A,V}:FA\otimes V\to V\otimes FA$ the half-braiding,
\begin{align}
 \pi_Y F(m)&=(\id_Y\otimes\ev_Y\otimes\id_{Y^*})(\pi_Y\otimes\pi_Y),
       &\pi_Y F(\eta)&=\coev_Y,\label{eq:matrix}\\
 (\id_Y\otimes\ell)\sigma_{A,Y}
      &=(\id_Y\otimes\ev_Y)(\pi_Y\otimes\id_Y).
       \label{eq:action}
\end{align}
Taking $Y=\one$ in \eqref{eq:matrix} gives $\ell F(m)=\ell\otimes\ell$. Naturality of $\sigma_{A,-}$ with respect to $\ell$ then gives
\[
 \ell F(m c_{A,A})=(\ell\otimes\ell)\sigma_{A,FA}
                  =\ell\otimes\ell=\ell F(m).
\]
By adjunction, $m c_{A,A}=m$.

Take the right partial trace of $m$ over $A$:
\[
     e=D^{-1}\operatorname{ptr}^{\,r}_{A}(m):A\longrightarrow\one,
     \qquad b=e m .
\]
As $m(\eta\otimes\id)=\id_A$ and $\dim A=D$, we have $e\eta=1$. On the $Y$-block the right partial trace closes the $Y^*$ factor to the scalar $d_{Y^*}=d_Y$, and the remaining straightening gives
\begin{equation}\label{eq:pair}
 F(e)|_{A_Y}=\frac{d_Y}{D}\rev_Y,\qquad
 F(b)|_{A_Y\otimes A_Y}
 =\frac{d_Y}{D}\rev_Y(\id_Y\otimes\ev_Y\otimes\id_{Y^*}).
\end{equation}
For $Y\ne Z$ the restriction of $F(b)$ to $A_Y\otimes A_Z$ is zero. Under $(YY^*)^*\simeq YY^*$ the second identity in \eqref{eq:pair} reads
\[
 F(b)|_{A_Y\otimes A_Y}=\frac{d_Y}{D}\ev_{A_Y}
                         =\frac{d_Y}{D}\rev_{A_Y}.
\]
The last equality uses the pivotal duality formulas. Thus $b$ is nondegenerate and pivotally symmetric. The forgetful functor is faithful and reflects isomorphisms, so the inverse copairing $C:\one\to A A$ lies in the center. On the unit block this gives, with $\iota_\one:\one\to FA$ the summand inclusion,
\begin{equation}\label{eq:unitblock}
                     (\ell\otimes\id)F(C)=D\iota_\one .
\end{equation}
Using this self-duality, let $\sigma=c_{A,A}$. Since $b\sigma^{-1}=b$ and $c_{A,AA}(\id\otimes C)=C\otimes\id$, the partial-trace formula for the twist gives
\[
 \theta_A=(\id\otimes b)(\sigma\otimes\id)(\id\otimes C)
          =(\id\otimes b\sigma^{-1})(C\otimes\id)=\id_A.
\]
Thus $A$ satisfies the hypotheses of Theorem~\ref{thm:graph}.

For $V\in\B$ define a morphism $u_V:V\to AV$ in $\B$ by
\begin{equation}\label{eq:lift}
       u_V=(m\otimes\id_V)(\id_A\otimes c_{V,A}c_{A,V})(C\otimes\id_V).
\end{equation}
\begin{center}\liftpicture\end{center}
Write $P^\C_{\one}$ for the unit-isotypic projection in $\C$. After applying $F$ we have
\begin{equation}\label{eq:lift-read}
       (\ell\otimes\id)F(u_V)=D P^\C_{\one}(FV).
\end{equation}
To see this, use $\ell F(m)=\ell\otimes\ell$ and evaluate the first leg of $F(C)$ by \eqref{eq:unitblock}. Naturality of the half-braiding of $V$ with respect to $\ell$ removes the second crossing. Thus
\[
 \begin{aligned}
 (\ell\otimes\id)F(u_V)
 &=D(\ell\otimes\id)F(c_{V,A})\,\sigma_{A,FV}(\iota_\one\otimes\id)\\
 &=D(\id\otimes\ell)\sigma_{A,FV}(\iota_\one\otimes\id).
 \end{aligned}
\]
On a simple summand $Y$ of $FV$, equation~\eqref{eq:action} reduces the last expression to
\[
 D(\id_Y\otimes\ev_Y)(\pi_Y\iota_\one\otimes\id_Y)
 =D\,\delta_{Y,\one}\id_Y.
\]
This proves \eqref{eq:lift-read}.

Let $Z=L V R$ be a word of central objects. Enlarge it to $AZ$ and define
\begin{equation}\label{eq:window}
 H_{L,V,R}=(m\otimes\id_Z)
       (\id_A\otimes c_{L,A}\otimes\id_{V R})
       (\id_{A L}\otimes u_V\otimes\id_R) .
\end{equation}
Put $q=\ell\otimes\id_{FZ}:F(AZ)\to FZ$. It is a split epimorphism since $q(F(\eta)\otimes\id)=\id_{FZ}$. Multiplicativity of $\ell$ and naturality of the half-braiding of $L$ give
\begin{equation}\label{eq:descend}
 q F(H_{L,V,R})=
      D\big(\id_{F L}\otimes P^\C_{\one}(F V)\otimes\id_{F R}\big) q .
\end{equation}

For any $U\in\B$ put $b_Y=[FU:Y]$. Set $Z=UU^*U$ and define
\begin{equation}\label{eq:two}
 T=H_{\one,UU^*,U}\,H_{U,U^*U,\one}\in\End_{\B}(AZ).
\end{equation}
Consider the map
\[
 \Psi:\Hom_{\B}(U,AZ)\longrightarrow \Hom_{\C}(FU,FZ),
 \qquad h\longmapsto(\ell\otimes\id)F(h).
\]
The isomorphisms giving $\Psi$ are
\[
 \begin{aligned}
 \Hom_\B(U,AZ)&\simeq\Hom_\B(UZ^*,A)\\
 &\simeq\Hom_\C(FU\,F(Z^*),\one)\simeq\Hom_\C(FU,FZ).
 \end{aligned}
\]
The middle step is adjunction. The two outer steps bend the $Z$ strand in opposite directions. Write $P_{12}$ and $P_{23}$ for the unit projections on the two adjacent pairs in $FZ$. Applying \eqref{eq:descend} twice gives
\[
 \Psi(T_{[U]}h)=qF(T)F(h)=D^2P_{12}P_{23}\Psi(h).
\]

\begin{proposition}\label{prop:four}
For each $n\ge1$,
\begin{equation}\label{eq:four}
 \displaystyle \operatorname{tr}(T_{[U]}^n)
   =\sum_{Y\in\Irr\C} b_Y^4 \left(\frac{D}{d_Y}\right)^{2n}.
\end{equation}
\end{proposition}
\begin{proof}
Choose split simple decompositions of $FU$, its dual, and the source copy of $FU$. The unit projections are natural, so they act separately on every triple $Y_1Y_2^*Y_3$, including its multiplicity indices. Both projections can act nontrivially only when $Y_1=Y_2=Y_3=Y$. On $YY^*Y$ the two projections and two maps from $Y$ are
\[
 \begin{aligned}
 P_{12}&=(\coev_Y\rev_Y/d_Y)\otimes\id_Y,
 &a&=\coev_Y\otimes\id_Y,\\
 P_{23}&=\id_Y\otimes(\rcoev_Y\ev_Y/d_Y),
 &a'&=\id_Y\otimes\rcoev_Y .
 \end{aligned}
\]
The snake identities give
\[
 P_{23}a=d_Y^{-1}a',\qquad P_{12}a'=d_Y^{-1}a,
 \qquad (P_{12}P_{23})a=d_Y^{-2}a .
\]
Since $\operatorname{im}(P_{12}P_{23})\subseteq a(Y)$, the nonzero part on $\Hom_\C(FU,YY^*Y)$ is exactly $a\circ\Hom_\C(FU,Y)$. Its eigenvalue after scaling is $(D/d_Y)^2$. The multiplicity is
\[
 \underbrace{b_Y^3}_{\text{copies of }YY^*Y\text{ in }FZ}
 \cdot\underbrace{\dim\Hom_\C(FU,Y)}_{\text{source multiplicity}}
 =b_Y^4 .
\]
Taking the ordinary trace of the $n$-th power gives \eqref{eq:four}.
\end{proof}

\begin{remark}
In $\C=\operatorname{Vec}_{\mathbb Z/2}$ take $d_\one=1$, $d_g=-1$ and let $U$ have underlying object $\one\oplus g$ with trivial half-braiding on grades. Here $D=2$ and $b_\one=b_g=1$. The two traces are
\[
 \Tr_\C\big((D^2P_{12}P_{23})^n\big)=(1-1)4^n=0,
 \qquad \operatorname{tr}(T_{[U]}^n)=(1+1)4^n.
\]
The source multiplicity in $\Psi$ prevents this cancellation.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose $U=I(X)$. The $Y=\one$ term of \eqref{eq:central} gives
\[
 b_X=[FI(X):X]=\sum_{Y\in\Irr\C}[YXY^*:X]\ge[\one X\one^*:X]=1 .
\]
Take $V=AZ$, $Q=U$ and $T$ from \eqref{eq:two} in \eqref{eq:block}. Each closed diagram on the right uses only structural operations, $m$ and $C$. By Proposition~\ref{prop:links} and Theorem~\ref{thm:graph}, $v(c\,\operatorname{tr}(T_{[U]}^n))\ge0$. Substituting $c=D^2$ and \eqref{eq:four} gives
\begin{equation}\label{eq:master}
       v\left(D^2\sum_Y b_Y^4\left(\frac{D}{d_Y}\right)^{2n}\right)\ge0
                         \qquad(n\ge1).
\end{equation}
Put $\lambda_Y=(D/d_Y)^2$ and $\Lambda=\{\lambda_Y:b_Y>0\}$. Grouping equal bases in \eqref{eq:master} gives
\[
 D^2\sum_Y b_Y^4\lambda_Y^n
 =\sum_{\lambda\in\Lambda} a_\lambda\lambda^n,
 \qquad
 a_\lambda=D^2\sum_{Y:\,\lambda_Y=\lambda}b_Y^4\ne0 .
\]
Each inner sum is a positive integer. Since $b_X\ge1$, $\lambda_X\in\Lambda$, and Lemma~\ref{lem:power} with $\rho=0$ yields
\[
 0\le v(\lambda_X)=2v(D/d_X).
\]
The finite place $v$ was arbitrary. Hence $D/d_X\in\Zbar$.
\end{proof}

\section*{Use of artificial intelligence}
OpenAI's GPT-6.2 assisted with the mathematical research, proof checking, and preparation of this manuscript. Complete human verification is still in progress.

\end{document}